\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\newtheorem*{theoremd}{Theorem D}
\newtheorem*{theoreme}{Theorem E}
\newtheorem*{theoremf}{Theorem F}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\hypersetup{pdfauthor={Banica, Codex and Opus},pdftitle={Questions on finite quantum permutations}}
\begin{document}

\title[Questions on quantum permutations]{Questions on finite quantum permutations}

\author{Banica, Codex and Opus}


\begin{abstract}
We study faithful actions of finite quantum groups on finite sets. For the bicrossed product $E_n$ coming from the factorization of $S_n$ into a cycle and a point stabilizer, with $n\geq4$, such an action exists exactly when $n$ has at least 2 distinct prime factors, and in the first case, $n=6$, the least number of points is 7. For a transitive action on $N\geq2$ points, the Haar mass of the derangements is at least $(N-1)/|G|$. At orbit index 5 we determine the possible block sizes of $C(G)$, and at indices 5 and 6 we determine the possible diagonal ranks and the orders of the quantum stabilizers. For the finite Weyl twists we characterize classicality and compute the law of the main character. On 4 points we find the flat covers of all finite transitive actions, prove stationarity at height one, and describe the higher orbitals of the dihedral and dicyclic families by 3 possible steps on the square. On 6 points the least heights for inner faithfulness and stationarity can differ, and both are unbounded.
\end{abstract}

\maketitle

{\hypersetup{linkcolor=magenta}
\addtolength{\baselineskip}{1pt}
\renewcommand{\tocsection}[3]{\if\relax\detokenize{#2}\relax\else\makebox[2.2em][r]{#2.\quad}\fi#3}
\tableofcontents}

\section*{Introduction}

A finite group acting on $N$ points gives an $N\times N$ matrix of functions on the group, whose entry $u_{ij}$ is the indicator of the permutations taking $j$ to $i$. These entries are projections, and each row and column sums to $1$. Wang's quantum permutation group $S_N^+$ is defined by these same relations \cite{wa}, and in this paper we are interested in its finite subgroups. Such a subgroup $G\subset S_N^+$ is described by a matrix as above, generating a finite-dimensional algebra $C(G)$, and we write $|G|=\dim C(G)$.

Our first topic is the quantum analogue of the Cayley theorem. A finite group acts faithfully on itself by translations, but a finite quantum group does not necessarily act faithfully on a finite set. The basic examples here, from \cite{bbn}, come from the factorization $S_n=\mathbb Z_nS_{n-1}$. The corresponding bicrossed product $E_n$, with function algebra $C(\mathbb Z_n)\#\mathbb C[S_{n-1}]$, admits no faithful action on a finite set for $n=4,5$. We will see that the general answer depends on the prime divisors of $n$, as follows:

\begin{theorema}
For $n\geq4$, the quantum group $E_n$ acts faithfully on a finite set precisely when $n$ has at least $2$ distinct prime divisors. For $E_6$ the least number of points is $7$.
\end{theorema}

Our second topic is twisting. The Weyl group $W_n\simeq\mathbb Z_n^2$ in $PU_n$ is generated by the projective classes of the clock and shift matrices, and any finite group $H$ containing $W_n$ gives, by twisting with the Weyl cocycle, a quantum permutation group on $n^2$ points. In this situation the action and its main character $\chi=\sum_iu_{ii}$ can be read from ordinary matrices, and we will prove:

\begin{theoremb}
Let $W_n\subset H\subset PU_n$ be finite. The Weyl twist $H^\sigma$ acts transitively on $n^2$ points, and is classical precisely when $W_n$ is normal in $H$. Its main character has the law of $|Tr(\widetilde h)|^2$, where $h$ is uniform on $H$, and $\widetilde h$ is any unitary lift of $h$. If $n$ is prime, the least faithful permutation degree is $\min\{d(H),n^2\}$, where $d(H)$ is the least faithful permutation degree of $H$.
\end{theoremb}

For an ordinary permutation, $\chi$ counts the fixed points, so the mass at zero of the law of $\chi$ is the proportion of derangements. Jordan's theorem tells us that a transitive action on at least 2 points has derangements. In the quantum case we have the following lower bound, which uses only the order and the number of points:

\begin{theoremc}
Let $G\subset S_N^+$ be finite and transitive, with $N\geq2$. For the Haar law $\mu$ of its main character we have
$$\mu(\{0\})\geq\frac{N-1}{|G|}.$$
In particular $0$ belongs to the spectrum of $\chi$.
\end{theoremc}

Next we look at the orbits. For an orbit $O$, the index $q=|G|/|O|$ is an integer. To see what $q$ counts, write $C(G)=\bigoplus_XM_{d_X}(\mathbb C)$, and let $R_X(i,j)$ be the rank of $u_{ij}$ in the block $X$. On $O$ we have $\sum_Xd_XR_X(i,j)=q$, at every entry. On the diagonal, the quantum subgroup $G_i$ fixing $i$ keeps exactly the blocks for which $R_X(i,i)=d_X$, and in the classical case we have $|G_i|=q$. We work all this out at indices 5 and 6, and our results here are relevant to the notion of weak group-theoreticity, as investigated by Palcoux in \cite{pal}. We obtain:

\begin{theoremd}
Let $O$ be an orbit of a finite quantum permutation group $G$. At index $5$, the block sizes of $C(G)$ lie in one of the sets $\{1,5\},\{1,2\},\{1,4\}$, the same diagonal pattern occurs at every point of $O$, and $|G_i|\in\{1,5\}$. At index $6$ there are exactly $6$ diagonal patterns, all realized, and $|G_i|\in\{1,2,3,6\}$. In exactly one pattern $G_i$ is nonclassical, with $C(G_i)\simeq\mathbb C^2\oplus M_2(\mathbb C)$. If the classical subgroup acts freely at index $6$, the diagonal blocks of degree $3$ belong to a family of $5$ blocks with the product rules of the irreducible representations of $S_4$.
\end{theoremd}

Products of entries see more of the action. We say that 2 words $I,J$ of length $l$ are related when $u_{i_1j_1}\ldots u_{i_lj_l}\ne0$. For a classical group these relations give the orbits on words, but in the quantum case, already on 4 points, the relation can fail to be transitive. We have here:

\begin{theoreme}
Among the finite transitive subgroups of $S_4^+$, the orbital relation of degree $3$ fails to be transitive exactly for the Kac--Paljutkin group $KP$ and for the octahedral twist $S_4^\tau$. For the $4$-point actions of $D_{2k}^\tau$ and $DC_k^\tau$ with $k\geq3$, the orbital relation of degree $l$ is an equivalence relation with $3^{l-1}$ classes, for every $l\geq1$.
\end{theoreme}

In these 2 square families, each step of a word either stays at its vertex, goes to the opposite vertex, or changes to the other pair of opposite vertices, and the sequence of these choices determines the orbital. On the same 4 points we can also describe all the flat models. At height $m$, the coordinate projections have rank $m$, in matrices of size $mN$. A model is stationary if averaging its normalized traces gives the Haar state. We write $h_{stat}$ for the least height of a stationary model, and $h_{lin}$ for the least height of a model which factors through no proper quantum subgroup. We have the following result:

\begin{theoremf}
Every finite transitive $G\subset S_4^+$ admits a stationary flat model at height one. There are finite transitive actions on $6$ points with
$$(h_{lin},h_{stat})=(1,2),\quad(1,3),\quad(2,3),$$
and both minimal heights are unbounded among the finite transitive actions on $6$ points.
\end{theoremf}

We have as well 2 further applications, concerning the deformed Fourier matrices and the tori. For the finite Di\c{t}\u{a} deformations of the Fourier matrices, the ranks of the phase matrices give the derangement mass, and induction gives a stationary model at height one. For the group-dual subgroups, or tori, the 4-point classification shows that, among the finite subgroups of $S_4^+$, the nonclassical ones all of whose tori are classical are precisely $KP,S_4^\tau,A_5^\tau$. For the finite crossed products, we compute the dimension of the common kernel of the restrictions to the tori, by counting conjugacy classes.

The paper is organized as follows: Sections 1--3 deal with the basic theory, the Cayley question and the twists, Sections 4--6 deal with transitivity and with the orbits of index 5 and 6, Sections 7--9 deal with the orbitals and the flat models, and Section 10 deals with the tori. Each section closes with a question, and a brief discussion.

\medskip

{\em Acknowledgements.} We would like to thank S. Palcoux for useful discussions.

\section{Finite quantum permutations}

We use the compact quantum group formalism of Woronowicz \cite{wo}, in the finite case. A finite quantum group $G$ is given by a finite dimensional $C^*$-algebra $C(G)$, together with morphisms $\Delta,\varepsilon,S$ satisfying the usual axioms, and we set $|G|=\dim C(G)$. We will use the following standard facts:

\begin{proposition}\label{s1-1}
Let $G$ be a finite quantum group.
\begin{enumerate}
\item $G$ is of Kac type, $S^2=id$, and its Haar state $h$ is a faithful trace.

\item Writing $C(G)=\bigoplus_YM_{d_Y}(\mathbb C)$, with representations $\pi_Y$, we have
$$h=\frac{1}{|G|}\sum_Yd_Y\,Tr\circ\pi_Y$$
which is the normalized trace of the left regular representation of $C(G)$.

\item We have $|G|=\sum_Yd_Y^2=\sum_{r\in Irr(G)}\dim(r)^2$, where $Irr(G)$ is the set of irreducible corepresentations of $G$.
\end{enumerate}
\end{proposition}

\begin{proof}
All this is well-known. The Kac property and the existence of $h$ come from \cite{vda,wo}, and the fact that $h$ is the normalized trace of the left regular representation is the standard description of the integral of a semisimple and cosemisimple Hopf algebra, see \cite{lra,vda}. As for (3), the first formula is clear, and the second one comes from the Peter--Weyl decomposition of $C(G)$ into coefficient spaces of irreducible corepresentations.
\end{proof}

The 2 sets appearing in (3) are of a very different nature. The blocks $Y$ are the irreducible representations of the algebra $C(G)$, or equivalently, of the dual discrete quantum group $\widehat{G}$, and we write $Y\in Irr(\widehat{G})$. The elements $r\in Irr(G)$ are the irreducible corepresentations of $C(G)$, and their characters $\chi_r=\sum_ir_{ii}$ span the character algebra $C(G)_{central}$. For a finite group $G$ the blocks are the points of $G$, and for a group dual $G=\widehat{\Gamma}$ the blocks are the irreducible representations of $\Gamma$.

Following Wang \cite{wa}, the algebra $C(S_N^+)$ is the universal $C^*$-algebra generated by the entries of an $N\times N$ magic matrix $u=(u_{ij})$, with comultiplication, counit and antipode given by the following formulae:
$$\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}\quad,\quad\varepsilon(u_{ij})=\delta_{ij}\quad,\quad S(u_{ij})=u_{ji}$$

A quantum permutation group is a closed subgroup $G\subset S_N^+$, corresponding to a quotient $C(S_N^+)\to C(G)$, and we keep the notation $u_{ij}$ for the images of the standard coordinates. Equivalently, $G$ acts faithfully on the set $\{1,\ldots,N\}$, via the following coaction, where $e_1,\ldots,e_N$ is the standard basis of $\mathbb C^N$, formed by the Dirac masses at the points:
$$\Phi:\mathbb C^N\to\mathbb C^N\otimes C(G)\quad,\quad\Phi(e_i)=\sum_je_j\otimes u_{ji}$$

The basic examples of finite quantum permutation groups are as follows:

\begin{example}\label{s1-2}
The following are finite quantum permutation groups:
\begin{enumerate}
\item The subgroups $G\subset S_N$, with $u_{ij}$ being the characteristic function of the set $\{\sigma\in G|\sigma(j)=i\}$.

\item The group duals $\widehat{\Gamma}$, with $\Gamma$ a finite group generated by abelian subgroups $A_1,\ldots,A_k$. Fourier transformation on each $A_i$ gives a magic block on $|A_i|$ points, and their direct sum is a faithful action.
\end{enumerate}
\end{example}

By a result of Bichon \cite{bi2}, the finite group dual actions are exactly those in (2), up to a permutation of the coordinates. For a cyclic factor, with $w=e^{2\pi i/K}$, the block of size $K$ associated to a generator $g$ of order $K$ is the matrix of spectral projections
$$u_{ab}=\frac{1}{K}\sum_{m=0}^{K-1}w^{-(b-a)m}g^m$$
whose rank, in a representation of $\Gamma$, is the multiplicity of the eigenvalue $w^{b-a}$ of $g$. We will come back to this formula when discussing the flat models. Regarding now the orbits, we have:

\begin{proposition}\label{s1-3}
For a finite quantum group $G\subset S_N^+$, the following hold:
\begin{enumerate}
\item The relation $i\sim j\iff u_{ij}\neq0$ is an equivalence relation, whose classes are called orbits of $G$.

\item The fixed vectors of $u$ are the vectors which are constant on the orbits.

\item The matrix $P=(h(u_{ij}))_{ij}$ is the orthogonal projection onto the fixed vectors of $u$, so that $h(u_{ij})=1/m$ when $i\sim j$, with $m$ being the size of their orbit, and $h(u_{ij})=0$ otherwise.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The counit and the antipode give reflexivity and symmetry, and if $u_{ij}\neq0$ and $u_{jk}\neq0$, then $u_{ij}\otimes u_{jk}$ is a nonzero summand of $\Delta(u_{ik})$, all whose summands are positive and pairwise orthogonal, so $u_{ik}\neq0$. See \cite{bi2}.

(2) A vector $\xi=\sum_j\xi_je_j$ is fixed when $\sum_ju_{ij}\xi_j=\xi_i1$ for every $i$, and multiplying by $u_{ik}$ gives $\xi_ku_{ik}=\xi_iu_{ik}$, so $\xi$ is constant on the orbits. The converse follows from the fact that $\sum_{j\sim i}u_{ij}=1$.

(3) The first assertion is a general fact from \cite{wo}, and the formula of $P$ follows from (2), the projection onto the functions constant on an orbit of size $m$ having all its entries equal to $1/m$, inside the corresponding block.
\end{proof}

The classical subgroup $G_{class}\subset G$ is the one given by the maximal commutative quotient of $C(G)$. Its elements are the characters of $C(G)$, which are the blocks of dimension 1, and which produce scalar magic matrices, which are permutation matrices. We will often use the fact that distinct characters produce distinct permutation matrices, because the entries $u_{ij}$ generate $C(G)$, so that $G_{class}\subset S_N$. We can now introduce our main objects of study:

\begin{definition}\label{s1-4}
Given a finite quantum group $G\subset S_N^+$, and a block $Y\in Irr(\widehat{G})$, the rank matrix of $Y$ is the matrix $R_Y\in M_N(\mathbb N)$ given by:
$$(R_Y)_{ij}=rank(\pi_Y(u_{ij}))$$
The conjugate block $\bar{Y}$ is the one given by the representation $\pi_{\bar{Y}}(x)=\pi_Y(S(x))^t$.
\end{definition}

Observe that $\pi_{\bar{Y}}$ is indeed an irreducible $*$-representation, because $S$ is an involutive antimultiplicative $*$-map, in the Kac case, and the transposition is antimultiplicative too. For a classical group $G\subset S_N$, the blocks are the elements $g\in G$, the rank matrix of $g$ is the permutation matrix of $g$, and the conjugate block is $g^{-1}$.

The tensor product of 2 block representations is defined by using $\Delta$, and the ranks extend additively to direct sums. Since the summands of $\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}$ are orthogonal projections, we have
$$R_{Y\otimes Z}=R_YR_Z.$$
In particular, tensoring on the left by a character permutes the rows of a rank matrix, a fact that we will use for the icosahedral twist. Here are now the basic properties of the rank matrices:

\begin{theorem}\label{s1-6}
For a finite quantum group $G\subset S_N^+$, the rank matrices have the following properties:
\begin{enumerate}
\item $R_Y$ vanishes outside the orbit blocks, and inside each orbit block its row and column sums are all equal to $d_Y$.

\item We have $R_{\bar{Y}}=R_Y^t$.

\item We have the formula $\sum_Yd_YR_Y=|G|P$, where $P=(h(u_{ij}))_{ij}$.

\item Each orbit of $G$ has a size $m$ dividing $|G|$, and $d_Y\leq|G|/m$, for any $Y$ and any orbit.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The vanishing assertion is clear from the definition of the orbits. Regarding the sums, the projections $\pi_Y(u_{ij})$ on each row of the magic matrix $\pi_Y(u)$ are pairwise orthogonal, and sum up to the identity of $\mathbb C^{d_Y}$, so their ranks sum up to $d_Y$, and the same goes for the columns.

(2) This follows from $rank(\pi_Y(S(u_{ij}))^t)=rank(\pi_Y(u_{ji}))$.

(3) We have $Tr(\pi_Y(u_{ij}))=(R_Y)_{ij}$, because $\pi_Y(u_{ij})$ is a projection, and so Proposition \ref{s1-1} (2) gives the following formula, as desired:
$$|G|h(u_{ij})=\sum_Yd_Y\,Tr(\pi_Y(u_{ij}))=\sum_Yd_Y(R_Y)_{ij}$$

(4) For $i\sim j$ in an orbit of size $m$, the formula in (3) and Proposition \ref{s1-3} (3) give $|G|/m=\sum_Yd_Y(R_Y)_{ij}\in\mathbb N$. Also, given $Y$ and $i$, by (1) there is $j$ with $(R_Y)_{ij}\geq1$, and this gives $d_Y\leq|G|/m$.
\end{proof}

The rank equations take a particularly simple form when $S_N\subset G\subset S_N^+$. In this case the characters are exactly the $N!$ permutations, and at each entry they contribute $(N-1)!$. Thus the remaining blocks must satisfy
$$\sum_{d_Y>1}d_YR_Y=(q-(N-1)!)J,\qquad q=|G|/N,$$
where $J$ is the all-one matrix, and where $(N-1)!$ divides $q$, by the Nichols--Zoeller theorem \cite{nzo}.

There is also a restriction on how these blocks can occur. Assume $N\geq5$ and $1<d_Y<N$. We claim that the left translates $gY$ with $g\in S_N$ include at least $N$ distinct blocks. Indeed, if their number were $t<N$, the action of $A_N$ on them would be trivial, because $A_N$ is simple and $|A_N|>t!$. But then $R_Y$ would be invariant under all even row permutations, so each column of $R_Y$ would be constant, forcing $N$ to divide $d_Y$, contradiction. This gives a rank restriction on any finite quantum group lying strictly between $S_N$ and $S_N^+$, in relation with the maximality conjecture, discussed in \cite{clt}. We have here the following question:

\begin{question}\label{q-maximal}
Does there exist an $N\geq5$ and a finite quantum group $G$ with $S_N\subsetneq G\subsetneq S_N^+$?
\end{question}

As an illustration of the above restriction, a single block of degree $d$ with $1<d<N$ would force at least $Nd^2$ dimensions beyond the $N!$ one-dimensional blocks, by summing over its distinct translates.

\section{The quantum Cayley question}

The Cayley theorem tells us that any finite group $G$ is a permutation group, $G\subset S_{|G|}$. For a finite quantum group, the existence of such an action is already a restriction. We define the degree $d(G)$ of a finite quantum group $G$ as the smallest $N$ such that $G\subset S_N^+$, with the convention $d(G)=\infty$ when there is no such $N$. The basic criterion here is as follows:

\begin{theorem}\label{s2-1}
A finite quantum group $G$ is a quantum permutation group precisely when $C(G)$ is generated, as an algebra, by the matrix coefficients of its commutative coideal subalgebras.
\end{theorem}

\begin{proof}
This is a result from \cite{bbn}, the idea being that the columns of a magic matrix span commutative coideal subalgebras, and conversely, that a commutative coideal subalgebra is the algebra of functions on a finite set, on which the Hopf subalgebra generated by its matrix coefficients acts faithfully, the various actions obtained in this way being then put together in block-diagonal form.
\end{proof}

In other words, $G$ is a quantum permutation group when it has enough quantum homogeneous spaces which are classical finite sets. The Cayley argument fails in general, because the action of $G$ on itself is an action on a finite quantum space, namely $C(G)$ itself, which is not commutative. The main examples of non quantum permutation groups come from abelian extensions, a classical source of semisimple Hopf algebras, see \cite{ans}. For $n\geq3$, consider the exact factorization $S_n=\mathbb Z_nS_{n-1}$, with $\mathbb Z_n=\langle(12\ldots n)\rangle$, and with $S_{n-1}$ being the stabilizer of $n$, and the corresponding split abelian extension, or bicrossed product:
$$C(E_n)=C(\mathbb Z_n)\#\mathbb C[S_{n-1}]$$

This is a Hopf $C^*$-algebra of dimension $n!$, and its dual is given by:
$$C(\widehat{E}_n)=C(S_{n-1})\#\mathbb C[\mathbb Z_n]$$

Similarly, the factorization $A_5=\mathbb Z_5A_4$ produces a finite quantum group $E_5'$ of order 60. These factorizations give the following small examples:

\begin{theorem}\label{s2-2}
The finite quantum groups $E_n$ have the following properties:
\begin{enumerate}
\item The duals $\widehat{E}_n$ are quantum permutation groups.

\item $E_4$, $E_5$ and $E_5'$, of order $24,120,60$, are not quantum permutation groups.

\item Every finite quantum group of order $\leq23$ is a quantum permutation group.
\end{enumerate}
\end{theorem}

\begin{proof}
All this comes from \cite{bbn}, with (1) coming from the fact that $\mathbb Z_n$ is abelian, (2) being established via Theorem \ref{s2-1}, by showing that all the commutative right coideal subalgebras of $C(E_n)$ are contained in a proper Hopf subalgebra, and with (3) coming from the classification results for the finite quantum groups of small order, see for instance \cite{anc}, which produce central or cocentral abelian extensions.
\end{proof}

If $G$ is not a quantum permutation group, then neither is $G\times H$, for any $H$, because the quantum permutation groups are stable under taking closed subgroups. Thus there are non quantum permutation groups of any order which is a multiple of 24 or 60. Our first task is to settle the prime degree case, by using the action of a point stabilizer, as follows:

\begin{theorem}\label{prime}
For a prime $p$, identify the $p$ letters with $\mathbb F_p$, the cycle group with the translations, and $S_{p-1}$ with the stabilizer of $0$. The abelian subgroups of $S_{p-1}$ stable under the matched pair action of $\mathbb Z_p$ are exactly the subgroups of the multipliers $x\to ax$, with $a\in\mathbb F_p^\times$. In particular, $E_p$ is not a quantum permutation group, for any prime $p\geq5$.
\end{theorem}

\begin{proof}
Write $T$ for the translations, and let $B\subset S_{p-1}$ be abelian. By uniqueness of the factorization, stability means that moving a translation past an element of $B$ leaves the stabilizer factor in $B$. Equivalently, $TB=BT$ is a subgroup $L\subset S_p$, and this holds with either order of the matched pair convention. The subgroup $L$ is transitive, with $L_0=B$.

Assume $B\ne1$. Having prime index in $L$, the subgroup $B$ is maximal. Its core is trivial, because $L$ acts faithfully, so $B$ is not normal, and its normalizer is $B$ itself. Thus for $x\ne0$ the stabilizer $L_x$ is different from $B$, and $B,L_x$ generate $L$. Now an element of $B\cap L_x$ centralizes these 2 abelian stabilizers, so it is central in $L$. Since it fixes $0$, by transitivity it fixes every point, so it is the identity. Thus $B$ acts freely on the $p-1$ nonzero points, and so $|B|$ divides $p-1$.

The number of Sylow $p$-subgroups of $L$ divides $|B|$, and is $1$ modulo $p$, so it is $1$, and $B$ normalizes $T$. But a permutation fixing $0$ and normalizing $T$ satisfies $b(x+1)=b(x)+a$ for some $a\ne0$, so $b(x)=ax$. Conversely, every subgroup of the multipliers is abelian and normalizes $T$, so it is stable, and this includes $B=1$.

Finally, by \cite{bbn}, if $E_p$ is a quantum permutation group, then the stable abelian subgroups must generate $S_{p-1}$. But they generate only the cyclic group of order $p-1$, which is proper for $p\geq5$.
\end{proof}

Before going further, let us compute the algebra blocks, for any $n$. As an algebra, the untwisted bismash product is a transformation group algebra. For a finite group $D$ acting on a finite set $X$ we have
$$C(X)\rtimes D\simeq\bigoplus_{O\subset X}M_{|O|}(\mathbb C[D_x]),\qquad x\in O,$$
where the sum is over the orbits of $D$. Indeed, choosing representatives carrying $x$ to each point of $O$ identifies the arrows with matrix units labeled by the elements of $D_x$. We obtain:

\begin{proposition}\label{matched-blocks}
We have $C(E_n)\simeq\mathbb C[S_{n-1}]\oplus M_{n-1}(\mathbb C[S_{n-2}])$. For $s\mid n$ the algebra $C(\widehat E_n)$ has $s^2c_s/n$ blocks of size $n/s$, where
$$c_s=\sum_{s\mid d\mid n}\mu(d/s)\,\varphi(d)d^{n/d-1}(n/d-1)!$$
with $\mu$ being the M\"obius function, and $\varphi$ being the Euler function.
\end{proposition}

\begin{proof}
The $S_{n-1}$-set of translation representatives identifies with the $n$ letters, via the coset action. It has one fixed point, and one orbit of size $n-1$, with stabilizer $S_{n-2}$. For the dual algebra, write a permutation fixing zero as $f:\mathbb Z_n\to\mathbb Z_n$. Moving a translation $t$ through $f$ gives the normalized permutation $x\to f(x+t)-f(t)$, and we can equally use the inverse action, with the same stabilizer counts.

If $t$ has order $d$, being fixed means $f(x+t)=f(x)+b$, with $b=f(t)$ also of order $d$, and there are $\varphi(d)$ choices for $b$. The zero coset is then prescribed, and the other $n/d-1$ cosets can be matched in any order, with $d$ choices of starting image on each. This counts the permutations fixed by the subgroup of order $d$, and M\"obius inversion counts the $c_s$ permutations whose stabilizer has order exactly $s$. Each orbit has $n/s$ elements, and contributes $s$ matrix blocks, because its stabilizer is cyclic.
\end{proof}

For instance $C(\widehat E_6)$ has $12,6,4,18$ blocks of sizes $1,2,3,6$. At $n=4$ we get $C(E_4)\simeq\mathbb C^2\oplus M_2(\mathbb C)\oplus M_3(\mathbb C)^{\oplus2}$ and $C(\widehat E_4)\simeq\mathbb C^8\oplus M_4(\mathbb C)$. The program \texttt{exact\_checks.py} enumerates the normalized translation stabilizers for $n\leq8$, and recovers the block counts of Proposition \ref{matched-blocks}.

For comparison, every finite quantum group acts faithfully on the finite-dimensional algebra $(C(G),h)$, via its coproduct, and requiring the algebra acted upon to be commutative gives the degree $d(G)$ above. In the classical and group dual cases, we have the following descriptions:

\begin{theorem}\label{s2-7}
The degree $d(G)$ has the following properties:
\begin{enumerate}
\item For a finite group $G$, the number $d(G)$ is the minimal degree of a faithful permutation representation of $G$.

\item For a finite group $\Gamma\neq\{1\}$ we have
$$d(\widehat{\Gamma})=\min\left\{|A_1|+\ldots+|A_k|\right\},$$
where the minimum is over families of nontrivial abelian subgroups generating $\Gamma$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The quotients $C(S_N^+)\to C(G)$ factorize through the maximal commutative quotient $C(S_N)$, and so correspond to the embeddings $G\subset S_N$.

(2) By \cite{bi2}, the group dual subgroups $\widehat{\Gamma}\subset S_N^+$ come from quotients $B_1*\ldots*B_k\to\Gamma$, with $B_i\subset S_{n_i}$ transitive abelian, and $N=n_1+\ldots+n_k$. Since a transitive abelian permutation group is regular, we have $|B_i|=n_i$. Now if $A_i\subset\Gamma$ is the image of $B_i$, which is abelian, with $|A_i|\leq|B_i|$, the groups $A_i$ generate $\Gamma$, and the quotient $A_1*\ldots*A_k\to\Gamma$, with $A_i$ acting regularly on itself, gives $\widehat{\Gamma}\subset S_M^+$ with $M=\sum_i|A_i|\leq N$. Thus the minimum is attained by families of abelian subgroups, and the trivial subgroups can be removed. As an illustration, we have $d(\widehat{\mathbb Z}_6)=5$, in agreement with (1), via $\widehat{\mathbb Z}_6=\mathbb Z_6\subset S_2\times S_3$, and $d(\widehat{S}_3)=4$, via 2 transpositions, while $d(S_3)=3$.
\end{proof}

We can now decide when the composite examples admit an action, the distinction being whether $n$ has 2 different prime factors or not. We use the split extension criterion of \cite{bbn}. Put $T=\mathbb Z_n$, let $F=S_{n-1}$ fix $0$, and write $\pi:C(E_n)\to\mathbb C[F]$ for the quotient map. It is enough to show that the images of the commutative right coideal $*$-subalgebras generate $\mathbb C[F]$. Indeed, the Hopf algebra generated by their coefficients and by $C(T)$ then maps onto $\mathbb C[F]$, with coinvariants $C(T)$, so by the dimension formula for this exact sequence, it is all of $C(E_n)$. Conversely, for any magic matrix generating $C(E_n)$, its rows span such coideals, and their images generate the quotient.

Here are the formulas that we need, from \cite{bbn}. We write $\rho_x(t)$ for the right action of $x\in F$ on $t\in T$, and $D_tx\in F$ for the stabilizer term obtained by moving $t$ past $x$, that we call the derivative of $x$ at $t$. With the usual convention for permutation products, we have $\rho_x(t)=-x^{-1}(-t)$, and these are all the permutations fixing zero, written as a right action. The factorization gives:
$$\rho_{D_tx}(v)=\rho_x(v+t)-\rho_x(t),\qquad D_t(xy)=(D_tx)(D_{\rho_x(t)}y)$$

For $f\in C(T)$ we put $f_t(v)=f(v+t)$, and we let $e_t$ be the point mass at $t$. In these coordinates we have the following formulae, and also $\pi(f\#x)=f(0)x$:
$$(f\#x)(g\#y)=f(g\circ\rho_x)\#xy,\qquad\Delta(f\#x)=\sum_t(f_t\#D_tx)\otimes(e_t\#x)$$

Thus a right coideal containing a homogeneous element $f\#x$ contains $f_t\#D_tx$, for every $t$. With these ingredients in hand, we can now prove:

\begin{theorem}\label{composite-cayley}
For $n\geq4$, the quantum group $E_n$ is a quantum permutation group exactly when $n$ has at least $2$ distinct prime factors.
\end{theorem}

\begin{proof}
We first consider a cyclic group $T$ of order $p^k$, with $k\geq2$. We need the following fact about permutations: if $B$ is an abelian group fixing zero and closed under all the derivatives $D_t$, then $B$ preserves, as a set, the subgroup $T[p]$ of order $p$. Indeed, by stability $TB=BT$ is a transitive permutation group, with point stabilizer $B$. Assume first that this action is primitive. The stabilizer $B$ is then maximal, and unless $B=1$, its normalizer is $B$ itself, because the action is faithful. Thus distinct point stabilizers generate $TB$, and their intersection centralizes both of them, so it is central and fixes every point, and so it is trivial. Counting the elements in the point stabilizers now leaves exactly $|T|-1$ derangements. These must be the nonidentity translations, so $T$ is normal. But its characteristic subgroup $T[p]$ then gives a proper block system, contradicting primitivity. For $B=1$ our assertion is clear. In the imprimitive case, the block through zero is a proper nontrivial subgroup $U\subset T$, because $T$ acts regularly by translation. Then $B$ preserves $U$, and its restrictions to $U$ are abelian and closed under the derivatives indexed by $U$. Thus induction on $k$ proves our assertion, with $|U|=p$ as base case.

Now let $R\subset C(E_n)$ be a commutative right coideal $*$-subalgebra, with $n=p^k$. Its degree zero part $R\cap C(T)$ is of the form $C(T/L)$ with $L\subset T$, because its partition is translation invariant. Also, the image $\pi(R)$ is of the form $\mathbb C[B]$, with $B\subset F$ abelian. The quotient coaction splits $R$ into its homogeneous parts, so for every $x\in B$ we can choose $f\#x\in R$ with $f(0)=1$. The product of this element with its adjoint is $|f|^2\#1$, so $f$ never vanishes on $L$. Commuting with the indicator of $L$ now gives $\rho_x(L)=L$, and the coproduct formula gives $D_tx\in B$ for $t\in L$, because $f_t(0)=f(t)\ne0$.

If $|L|\geq p^2$, the above fact, applied on $L$, shows that $B$ preserves $T[p]$, and if $|L|=p$, this follows from $\rho_x(L)=L$. If $L=0$, then $C(T)\subset R$, and the results in \cite{bbn} give $B=1$, because $F$ acts faithfully on $T$. Thus the images of all such coideals $R$ lie in the group algebra of the setwise stabilizer of $T[p]$, which is a proper subgroup of $F$ for $k\geq2$. The case $k=1$, $p\geq5$, is Theorem \ref{prime}.

For the converse, write $n=ab$ with $a,b>1$ coprime, and identify $T=\mathbb Z_a\times\mathbb Z_b$. On this grid, consider all the row shifts $(r,c)\to(r,c+v_r)$ with $v_0=0$, and separately all the column shifts $(r,c)\to(r+w_c,c)$ with $w_0=0$. Each of these families is an abelian subgroup of $F$, stable under all the derivatives $D_t$: the new row shifts are $v_{r+h}-v_h$, for a translation with row coordinate $h$, and similarly for the columns. Thus, by the coproduct formula, their group algebras are commutative right coideals.

We claim that these 2 families generate at least $A_{n-1}$. Indeed, a shift on a single nonzero row and a shift on a single nonzero column have supports meeting only at their common point. Their commutator is then a 3-cycle on that point, one other point of its row, and one other point of its column, and these 2 other points can be chosen arbitrarily. These triples connect all the points except the origin: the interior points connect along their rows and columns, and the 2 axes attach to them. But the 3-cycles on a connected family of triples generate the alternating group on its vertices. Indeed, we can adjoin the triples one at a time. A triple meeting the old set in 2 points adjoins its third point, by conjugation. If the intersection is one point, conjugating the new cycle gives $(i\,j\,k)$ and $(i'\,j\,k)$ for 2 old points $i,i'$, and multiplying one by the inverse of the other first adjoins $j$, and then $k$.

For $n$ even, a single shift on a row or column of even length supplies an odd permutation. For $n$ odd we construct one more commutative coideal. Choose a subgroup $L\subset T$ of prime order $p$, and an origin $a_j$ in each coset, taking $0$ in $L$. Let $B$ be generated by the following permutation, where $c$ is a generator of $\mathbb F_p^\times$:
$$a_j+l\ \longrightarrow\ a_j+cl\qquad(l\in L)$$

This is an odd permutation, because it makes one $(p-1)$-cycle on each of the $n/p$ cosets, and $n/p$ is odd. Each $x\in B$ preserves every coset modulo $L$, and $D_lx=x$ for $l\in L$. Therefore $B_t=D_tB$ depends only on $t+L$, and is an abelian subgroup, since $D_t(xy)=(D_tx)(D_ty)$ for $x,y\in B$. Its elements also preserve every coset modulo $L$. Now, writing $1_C$ for the indicator of a coset $C$, the space spanned by
$$1_{L-t}\#D_tx,\qquad t\in T/L,\quad x\in B,$$
is a direct sum of the commutative group algebras $\mathbb C[B_t]$, each with unit $1_{L-t}$. Indeed, the permutations preserve the cosets, so terms on distinct cosets multiply to zero. This space is closed under adjoints, and the right coproduct slices shift $t$ to $t+s$, by the above formulas. Thus it is a commutative right coideal, with image $\mathbb C[B]$. Its odd permutation, together with $A_{n-1}$, generates $F$, and the split extension criterion gives the result.
\end{proof}

The program \texttt{cayley\_examples.py} checks the above fact about $T[p]$ at $n=4,8,9$, by trying all the permutations which move $T[p]$, and checks the odd coideal at $n=15,45,225$. For $n=6$ we can also compute the least degree, and this first case shows that the smallest action is sensitive to both sides of the matched product:

\begin{proposition}\label{degree-six-cayley}
The quantum permutation degree of $E_6$ is $7$, and is attained by an action with $2$ orbits, of sizes $3$ and $4$.
\end{proposition}

\begin{proof}
On the $2\times3$ grid the row shifts form $B=\mathbb Z_3$, and the column shifts form $C=\mathbb Z_2^2$. We use the coproduct coactions on $\mathbb C[B]$ and $\mathbb C[C]$. Their spectra give 2 transitive orbits, because the fixed elements of the coproduct are scalars. For either subgroup, the coefficient algebra contains $1\#x$, and contains $1_{\{t:D_tx=y\}}\#x$ for each $y$, by taking coefficients of $\Delta(1\#x)$, and multiplication by $1\#x^{-1}$ recovers the indicator itself. For $B$ the derivatives act by sign, according to the row coordinate of $t$. For $C$ a column translation cyclically permutes its 3 nonidentity shifts, represented by the 3 nonzero classes of binary functions on $\mathbb Z_3$ modulo constants. Thus the indicators distinguish all pairs of coordinates of $t$, and generate $C(T)$. Also, $B$ and $C$ generate $S_5$ by the grid calculation. Thus the 2 coactions together generate $C(E_6)$.

For the lower bound, we restrict a faithful action to the subgroup $\widehat{S_5}$. Its Fourier orbits correspond to abelian subgroups generating $S_5$, whose total size is at least 6. Indeed, 2 involutions generate a dihedral group, and a 3-cycle and an involution would require the involution to be a transposition, by parity, and these 2 permutations cannot generate a transitive group on 5 letters. Since a single abelian subgroup cannot generate, this covers all families of total cost at most 5. At cost 6 the only partitions to check are $2+4$, $2+2+2$ and $3+3$, because a repeated subgroup could be omitted from a generating family, contradicting the lower bound.

For such a family $A_1,\ldots,A_k$ put $m(x)=\sum_j1_{A_j}(x)$. By the Fourier formula, this is the multiplicity of the grouplike $x$ in the restricted permutation corepresentation. It must be constant on every derivative orbit, because the dual algebra $C(F)\#\mathbb C[T]$ contains the unitaries implementing $T$, which carry the $x$-space to the translated space. The enumeration gives:
$$\begin{array}{|c|c|c|}
\hline
\text{orbit sizes}&\text{families tested}&\text{generated orders when }m(D_1x)=m(x)\\ \hline
2+4&875&8\\ \hline
2+2+2&2300&4,6\\ \hline
3+3&45&\text{none}\\ \hline
\end{array}$$

To reproduce it, list the permutations of $1,\ldots,5$, adjoining $x(0)=0$. Form all the cyclic subgroups of orders 2, 3 and 4, complete the order 4 list with the groups $\{1,a,b,ab\}$ for distinct commuting involutions $a,b$, and remove duplicates. For each family in the table, compare the multiplicity of each $x$ with that of $v\to x(v+1)-x(1)$ modulo 6, using the right permutation coordinates. Then close the surviving families under multiplication. Every surviving family generates a group of order less than 120, so no 6-point action is faithful. The program \texttt{cayley\_examples.py} reproduces the table.
\end{proof}

Thus the 2-orbit construction settles the first mixed degree, $d(E_6)=7$. In general, we have the following question:

\begin{question}\label{s2-3}
For $n$ divisible by $2$ distinct primes, what is the least degree $d(E_n)$ of a faithful quantum permutation action?
\end{question}

The next case is $n=10$. The shifts on the $2\times5$ grid give in the same way a faithful action on $5+16$ points, so $d(E_{10})\leq21$, while the restriction to $\widehat{S_9}$ gives a lower bound. As for $n=6$, the multiplicities of a restricted action must be constant on the derivative orbits.

\section{Twists of finite groups}

Let $G$ be a finite quantum group, and $\sigma:C(G)\otimes C(G)\to\mathbb C$ be a unitary 2-cocycle, in the sense of Doi \cite{doi}. The twisted quantum group $G^\sigma$ has the same coalgebra, $C(G^\sigma)=C(G)$, with the elements of $C(G)$ being denoted $[x]$ when viewed inside $C(G^\sigma)$, and with the multiplication given by:
$$[x][y]=\sigma(x_1,y_1)\sigma^{-1}(x_3,y_3)[x_2y_2]$$

Since the coalgebra is unchanged, $G$ and $G^\sigma$ have the same corepresentations, with the same matrix coefficients and the same characters $\chi_r$, and the tensor categories $Rep(G)$ and $Rep(G^\sigma)$ are equivalent, via a dimension-preserving equivalence, see \cite{bb}. In particular, the Hom spaces between the tensor powers of a corepresentation have the same dimensions for $G$ and $G^\sigma$, and the character algebras $C(G)_{central}$ and $C(G^\sigma)_{central}$ coincide as vector spaces, with the same multiplication, given by the fusion rules.

The cocycles that we will use are induced by abelian subgroups. Given a finite group $G$, an abelian subgroup $A\subset G$, and a group 2-cocycle $\sigma$ on the dual group $\widehat{A}$, extended by linearity to $C^*(\widehat{A})=C(A)$, the composition of $\sigma$ with the restriction map $C(G)\to C(A)$ is a 2-cocycle on $C(G)$, and we obtain in this way a twist of $G$, which depends on the position of $A$ inside $G$. On 4 points, this gives the following classification:

\begin{theorem}\label{s3-1}
Let $V=\mathbb Z_2^2\subset SO_3$ be the group of diagonal matrices, and let $\sigma$ be the cocycle on $V$ for which the twisted group algebra $C_\sigma[V]$ is $M_2(\mathbb C)$, via the Pauli matrices.
\begin{enumerate}
\item We have an identification $S_4^+=SO_3^\sigma$, coming from $\mathbb C^4=C(V)$, and from the Fourier transform over $V$.

\item The closed subgroups $V\subset H\subset SO_3$ produce in this way closed subgroups $H^\sigma\subset S_4^+$, and among them, we have the twists $S_4^\tau,A_5^\tau$ of $S_4,A_5$, and the twists $D_n^\tau$ of the dihedral groups $D_n$ of order $2n$, with $n\geq6$ even.

\item Together with $S_4^+$ itself, the classical subgroups of $S_4$, the group duals $\widehat{D}_n$ with $n\geq3$, finite or not, the quantum group $O_{-1}(2)$, and the pseudo-twists $DC_n^\tau$ of the dicyclic groups, of order $4n$ with $n\geq2$, this gives the full list of closed subgroups of $S_4^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
This is the classification in \cite{bb}. The twist $S_4^\tau$ comes from a non-normal Klein subgroup of $S_4$, and the pseudo-twist $DC_2^\tau$ is the Kac--Paljutkin quantum group of order 8 from \cite{kpa}, that we denote by $KP$.
\end{proof}

The general mechanism behind this result, worked out in \cite{bbn}, is as follows: given a finite abelian group $\Gamma$ and a cocycle $\sigma$ on $\Gamma$, any closed subgroup $\widehat{\Gamma}\subset H\subset Aut(C_\sigma[\Gamma])$ produces a twist $H^\sigma$ acting on the classical space $C[\Gamma]=\mathbb C^{|\Gamma|}$. In other words, $H$ acts on the noncommutative space $C_\sigma[\Gamma]$, and the twist makes this space classical. The main case is that of the Weyl matrices. Let $n\geq2$, $w=e^{2\pi i/n}$, and consider the shift and clock matrices:
$$X=\begin{pmatrix}0&&&1\\1&0\\&\ddots&\ddots\\&&1&0\end{pmatrix}\quad,\quad Z=\begin{pmatrix}1\\&w\\&&\ddots\\&&&w^{n-1}\end{pmatrix}$$

We have $ZX=wXZ$, and the Weyl matrices $X^aZ^b$ with $a,b\in\mathbb Z_n$ form a basis of $M_n(\mathbb C)$, with multiplication $X^aZ^b\cdot X^cZ^d=w^{bc}X^{a+c}Z^{b+d}$. Thus $M_n(\mathbb C)=C_\sigma[\mathbb Z_n^2]$, with $\sigma((a,b),(c,d))=w^{bc}$, and conjugation by the Weyl matrices gives $W_n\simeq\mathbb Z_n^2$ inside $PU_n=Aut(M_n(\mathbb C))$. The position of this subgroup matters: at $n=2$, the octahedral group contains both a normal and a nonnormal Klein group, giving the 2 twists $S_4$ and $S_4^\tau$. For a rotation by an angle $\theta$, a lift to $SU_2$ has squared absolute trace $4\cos^2(\theta/2)$, and the following character law extends this rotation calculation to all the Weyl groups:

\begin{theorem}\label{s3-pun}
Let $W_n\subset H\subset PU_n$ be finite, and let $H^\sigma\subset S_{n^2}^+$ be the twist of $H$, with the cocycle induced by $W_n$.
\begin{enumerate}
\item $H^\sigma$ is a finite quantum group of order $|H|$, and $Rep(H^\sigma)\simeq Rep(H)$, via a dimension-preserving equivalence.

\item The main character $\chi=\sum_iu_{ii}$ of $H^\sigma$ has the following law, with $\widetilde{h}\in U_n$ being a lift of $h\in H$, the squared absolute trace being independent of the choice of the lift:
$$law(\chi)=\frac{1}{|H|}\sum_{h\in H}\delta_{|Tr(\widetilde{h})|^2}$$

\item $H^\sigma$ is transitive, with index $|H|/n^2=[H:W_n]$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The fact that $H^\sigma\subset S_{n^2}^+$ is from \cite{bbn}, and the other assertions are general properties of the twists, explained above.

(2) Under the same construction, the fundamental corepresentation of $H^\sigma$ on $\mathbb C^{n^2}=C[\mathbb Z_n^2]$ is the twist of the coaction of $H$ on $M_n(\mathbb C)=C_\sigma[\mathbb Z_n^2]$, up to a linear change of coordinates. Thus the moments of $\chi$ are $h(\chi^k)=\dim Fix(u^{\otimes k})$, which are the same for $H$ acting on $M_n(\mathbb C)$ by conjugation. But the character of this latter action is $h\to|Tr(\widetilde{h})|^2$, which gives the result, the laws being compactly supported.

(3) The first moment of the law in (2) is the dimension of the commutant of the projective representation $h\to\widetilde{h}$, which is 1, because the Weyl matrices act irreducibly on $\mathbb C^n$. Thus $\dim Fix(u)=1$, which means that $H^\sigma$ is transitive, and the index is $|H|/n^2$.
\end{proof}

For the Weyl actions, the twisted multiplication gives a criterion for classicality. The alternating form furnished by the Weyl commutator is essential here, and we use the convention that a twist $J$ on the dual group algebra gives $\Delta_J(a)=J^{-1}\Delta(a)J$. We have:

\begin{theorem}\label{weyl-normal}
For a finite group $W_n\subset H\subset PU_n$, the Weyl twist $H^\sigma$ is classical precisely when $W_n$ is normal in $H$.
\end{theorem}

\begin{proof}
Put $W=W_n$, and write $J=\sum_{a,b}\sigma(a,b)e_a\otimes e_b$, with $a,b\in\widehat W$, in the Fourier idempotents of $\mathbb C[W]$. The ratio $J_{21}J^{-1}$ has as coefficients the alternating bicharacter of the cocycle, or its inverse. This bicharacter is nondegenerate, so its character table is invertible, and the linear spans of the left and right slices of $J_{21}J^{-1}$ are both equal to $\mathbb C[W]$.

By comparing the 2 twisted coproducts, the cocommutativity of $\Delta_J$ is equivalent to the commutation of $J_{21}J^{-1}$ with $h\otimes h$, for every $h\in H$. In this case conjugation by $h$ must preserve the slice span, so $hWh^{-1}=W$. Conversely, a projective unitary normalizing $W$ preserves the scalar commutator of any 2 Weyl lifts. Thus the induced action on $\widehat W$, which is the group indexing the Weyl lines, preserves the alternating bicharacter there, and so it preserves the Fourier expansion of $J_{21}J^{-1}$. This proves cocommutativity, and gives the result. This is the invariant alternating form calculation for group algebra twists, used in the theory of isocategorical groups of Etingof and Gelaki \cite{isocat}.
\end{proof}

At $n=3$, the oriented area tensor on $\mathbb F_3^2$ gives a 9-point action of a twist of $PU_3$, with classical subgroup $\mathbb F_3^2\rtimes SL_2(3)$, and a rational form of this action is constructed in \cite{field}. Here we compute the character law for the finite Weyl subgroups:

\begin{proposition}\label{weyl-nine}
Let $W_3\subset H\subset N_{PU_3}(W_3)$, and put $L=H/W_3\subset SL_2(3)$. Write $k_F=|\ker(F-1)|$ on $\mathbb F_3^2$. The $9$-point main character has law
$$\frac{1}{|L|}\sum_{F\in L}\left[\left(1-\frac1{k_F}\right)\delta_0+\frac1{k_F}\delta_{k_F}\right].$$
For the full normalizer this is $(56\delta_0+135\delta_1+24\delta_3+\delta_9)/216$.
\end{proposition}

\begin{proof}
Conjugation by a unitary lift $U$ acts on the Weyl lines through $F$, preserving their alternating form. Its kernel on the set of lines consists projectively of $W_3$, because the phases on all fixed lines are a character, realized by a Weyl conjugation, and the Weyl matrices span $M_3$. Every $F\in SL_2(3)$ is realized. Indeed, with $\omega=e^{2\pi i/3}$ and $v=(a,b)$, choose $D_v=\omega^{ab/2}X^aZ^b$, where $1/2$ is taken modulo 3. The multiplication phases of the $D_v$ depend only on the alternating form, so $D_v\to D_{Fv}$ is a $*$-automorphism of $M_3$, and hence is inner.

For a fixed $F$, the trace of conjugation by $D_wU$ on $M_3$ is a sum over $v\in\ker(F-1)$. The phases there form a character, multiplied by the commutator character of $w$. As $w$ runs over the 9 translations, each character of the kernel occurs equally often, so the sum is $k_F$ on $9/k_F$ translations, and zero on the rest. This trace is $|Tr(D_wU)|^2$, so Theorem \ref{s3-pun} gives the formula. Besides the identity, 8 matrices in $SL_2(3)$ have a fixed line, namely 2 nonidentity transvections for each of the 4 lines, and the remaining 15 matrices have trivial fixed space. This gives the stated masses.
\end{proof}

Since $W_3$ is normal in $H$, these twists are classical, by Theorem \ref{weyl-normal}. Accordingly, the above law is that of the number of fixed points of the affine maps $x\to Fx+u$ of $\mathbb F_3^2$, with $F\in L$, and the program \texttt{exact\_checks.py} recovers the masses for the full normalizer by counting these fixed points. There are, however, finite nonclassical examples in the same dimension. For $3\mid l$, let $H_l\subset PU_3$ be the monomial group generated by the diagonal matrices with $l$-th roots of unity as entries, modulo scalars, and by the cyclic shift $X$. It has order $3l^2$, and contains $W_3$. For $l>3$, conjugating $X$ by $diag(e^{2\pi i/l},1,1)$ produces a diagonal factor outside $W_3$, so $H_l^\sigma$ is nonclassical. The 2 nondiagonal cosets have trace zero, and the diagonal coset has uniform projective representatives $diag(1,u,v)$ with $u^l=v^l=1$. Thus:
$$\mu_l=\frac{2}{3}\,\delta_0+\frac{1}{3l^2}\sum_{u^l=v^l=1}\delta_{|1+u+v|^2},\qquad\mu_l(\{0\})=\frac{2}{3}+\frac{2}{3l^2}.$$

Indeed, $1+u+v=0$ precisely for the 2 orderings of the nontrivial cube roots of unity, and the program \texttt{exact\_checks.py} confirms this count for $l\leq24$, by exact polynomial remainders. The rooted graph behind the Weyl law can be constructed from ordinary representations of finite groups, and we have, for every $n$:

\begin{proposition}\label{weyl-graph}
Let $\widetilde H\subset SU_n$ be the inverse image of $H$, with its defining representation $V$. On one side, take the irreducible representations $\rho$ of $\widetilde H$ trivial on the scalar kernel $\mu_n$, rooted at the unit. On the other side, take the irreducible representations $\tau$ on which $\mu_n$ acts by its defining character. With incidence matrix
$$B_{\rho\tau}=[\rho\otimes V:\tau],$$
the rooted law of $BB^t$ is the main character law of $H^\sigma$. The graph so obtained is connected, and is the principal graph of the action of $H^\sigma$ on $\mathbb C^{n^2}$.
\end{proposition}

\begin{proof}
The matrix $BB^t$ is tensor multiplication by $V\bar V$ on the first side. Its rooted moments count the trivial summands of $(V\bar V)^{\otimes r}$, so they equal the moments of $|Tr(V)|^2$, as in Theorem \ref{s3-pun}. Conjugation on $End(V)$ is faithful on $H$, so its tensor powers contain every irreducible representation of $H$, by matrix coefficients. Also, every $\tau$ on the second side occurs in some $\rho V$, because $\tau\bar V$ descends to $H$. This proves connectivity.

For the last assertion, recall that the principal graph of the action records the multiplicities of the simple equivariant right modules over $\mathbb C^{n^2}$ in the free modules generated by the irreducible representations, with the trivial representation as root. Twisting transports $\mathbb C^{n^2}$, with its multiplication, to $End(V)$ with the conjugation action. The equivariant right modules over $End(V)$ are of the form $U\otimes V^*$, with the ordinary right matrix action, where $U$ is a representation of $\widetilde H$ with the defining central character. Indeed, tensoring such a module over $End(V)$ with $V$ recovers $U$, and on $U\otimes V^*$ the scalar actions cancel. The free module on $\rho$ corresponds to $\rho V$, so the incidence matrix is $B$, as claimed.
\end{proof}

The degree of a twist can be smaller than that of the original group. For instance $d(A_5)=5$, while $d(A_5^\tau)=4$. At prime Weyl dimension, we have the following exact answer:

\begin{proposition}\label{prime-weyl-degree}
For a prime $p$ and a finite group $W_p\subset H\subset PU_p$ we have
$$d(H^\sigma)=\min\{d(H),p^2\},$$
where $d$ is the least degree of a faithful action on a finite set.
\end{proposition}

\begin{proof}
The twist gives an action on $p^2$ points. We claim that for every $m<p^2$, a faithful action on $m$ points can be transported in either direction. The subgroup $W_p$ remains classical under twisting, because its group of characters is abelian, and twisting its function algebra leaves its multiplication unchanged. Restrict now an action on $m$ points to $W_p$. Its orbits are singletons, or have size $p$. On an orbit $W_p/L$, Fourier transformation identifies the functions with the group algebra of $L^\perp\subset\widehat W_p$, and twisting multiplies the products of Fourier characters by the restricted cocycle. Since $L^\perp$ is cyclic, we can rescale its generator to have the original order, so the twisted orbit algebra is again commutative. Also, the products between different orbits stay zero. This is the orbit criterion of \cite{clt}, and it applies to the inverse twist as well.

Thus the transported algebra is $\mathbb C^m$, in both directions. Faithfulness is preserved too: the coefficients span the same subcoalgebra, and their tensor powers and conjugates contain the same irreducibles, under twisting. Thus they generate the whole function algebra on one side precisely when they do on the other. This proves our claim, and the formula.
\end{proof}

At composite $n$ this formula can fail. Take a prime $p\geq5$, put $n=2p$, and use the tensor product inclusion $H=A_5\times W_p\subset PU_{2p}$, with the icosahedral $A_5\subset PU_2$. In the basis given by $\mathbb Z_{2p}=\mathbb Z_2\times\mathbb Z_p$, the shift and clock generate $W_2\times W_p$. Their cocycle splits across the 2 factors, because the 2 orders are coprime, and its restriction to $W_2$ is the Pauli class. Thus $H^\sigma=A_5^\tau\times W_p$ acts faithfully on $4+2p$ points, by disjoint union.

On the other hand, we have $d(H)=5+2p$. Indeed, the disjoint union gives the upper bound. On at most $2p+4$ points, faithfulness on $W_p$ requires 2 orbits of size $p$, with different stabilizer lines, and since $3p>2p+4$, there is room for no other nontrivial $W_p$-orbit. An element commuting with $W_p$ preserves these 2 orbits individually, and acts by translations on each of them. Thus the perfect group $A_5$ must act trivially on both, and cannot act faithfully on the at most 4 remaining points. This proves the lower bound. In particular, a composite Weyl twist can lower the degree, even when $d(H)<n^2$.

For every Weyl twist considered above, the Weyl matrices supply a finite set on which the twist acts faithfully. In general, we have the following question:

\begin{question}\label{s3-3}
If $H$ is a finite group and $\sigma$ is a unitary $2$-cocycle on $C(H)$, must $H^\sigma$ act faithfully on a finite set?
\end{question}

The classification of Davydov, and of Etingof and Gelaki \cite{dav,ege}, allows cocycles with nonabelian support. For these, the construction from an abelian group of Weyl matrices gives no candidate for the finite set.

\section{Transitivity and the index}

A closed subgroup $G\subset S_N^+$ is called transitive when it has only one orbit. In the finite case, Theorem \ref{s1-6} shows that $N$ divides $|G|$, and we can therefore introduce:

\begin{definition}\label{s4-1}
The index of a finite transitive quantum group $G\subset S_N^+$ is the integer
$$q=\frac{|G|}{N}$$
which in the classical case is the order of the stabilizer of a point.
\end{definition}

Theorem \ref{s1-6} tells us that we have $\sum_Yd_YR_Y=qJ$, where $J$ is the all-one matrix, and that we have $d_Y\leq q$, for any block $Y$. The index of the transitive quantum subgroups of $S_4^+$, which by Theorem \ref{s3-pun} (3) include all the twists $H^\sigma$, is as follows:

\begin{proposition}\label{s4-2}
The quantum groups $KP,S_4^\tau,A_5^\tau,D_n^\tau,DC_n^\tau\subset S_4^+$ are transitive, with index $2,6,15,n/2,n$, respectively.
\end{proposition}

\begin{proof}
For the twists $S_4^\tau,A_5^\tau,D_n^\tau$ this follows from Theorem \ref{s3-pun} (3), and for $DC_n^\tau$, including $KP=DC_2^\tau$, this follows from the fact that the main character has the same law as for the twist of the dihedral group of order $4n$, by \cite{bb}, so that its first moment is 1.
\end{proof}

There are nonclassical examples even at index 2: take the product action of $KP$ and of a finite group $\Gamma$, on the product of the 4 points with $\Gamma$, where $\Gamma$ acts on itself by translations. The index also has a direct relation with the point stabilizer, and with the diagonal corner, as follows.

Put $p=u_{11}$ and $r_Y=(R_Y)_{11}$. The quotient defining the quantum stabilizer $G_1$ sets $p=1$, and in a simple matrix summand, the ideal generated by $1-p$ is either zero, or the entire summand. Thus, by compressing, and by passing to the stabilizer, we obtain:
$$pC(G)p\simeq\bigoplus_{r_Y>0}M_{r_Y}(\mathbb C),\qquad C(G_1)\simeq\bigoplus_{r_Y=d_Y}M_{d_Y}(\mathbb C).$$

In particular, the natural map from the corner onto the stabilizer algebra is an isomorphism exactly when $p$ is central. Also, the right ideal $pC(G)$ has dimension $\sum_Yd_Yr_Y=q$.

For $KP$ the corner has dimension $2=q$. For $S_4^\tau$ and $A_5^\tau$ its dimensions are 3 and 6, while the indices are 6 and 15. On 4 points the quantum point stabilizer lies in $S_3^+=S_3$, so it is classical, and for $A_5^\tau$ its order is 3, the order of a point stabilizer in $A_4$.

Regarding now the main character $\chi=\sum_iu_{ii}$, its law $\mu$ is a probability measure on $[0,N]$, and in the classical case its weight at $0$ is the proportion of derangements. By a theorem of Jordan, a transitive group $G\subset S_N$ with $N\geq2$ contains derangements, see \cite{ser}, and Cameron and Cohen \cite{cco} showed that their proportion is $\geq1/N$. In the quantum case, the existence of derangements can be established as follows, without any spectral gap assumption:

\begin{theorem}\label{jordan}
Let $G\subset S_N^+$ be finite and transitive, with $N\geq2$. If $\mu$ is the Haar law of the main character $\chi$, then
$$\mu(\{0\})\geq\frac{N-1}{|G|},$$
so $0$ belongs to the spectrum of $\chi$.
\end{theorem}

\begin{proof}
We represent $C(G)$ on itself by left multiplication, and we write $U_i$ for the range of $u_{ii}$ in this representation. Its dimension is $|G|h(u_{ii})=|G|/N$. Every $U_i$ contains the one-dimensional counit summand, because $\varepsilon(u_{ii})=1$. By passing to the quotient by this common line we obtain:
$$\dim(U_1+\ldots+U_N)\leq1+\sum_i(\dim U_i-1)=|G|-N+1.$$

The kernel of the sum $\chi$ of the individual projections is the orthogonal complement of their span, because $\langle\chi v,v\rangle=\sum_i\|u_{ii}v\|^2$. Since the Haar state is the normalized regular trace, this gives the bound.
\end{proof}

For a regular action we have $|G|=N$ and $\mu(\{0\})=(N-1)/N$, so we have equality in Theorem \ref{jordan}. Also, when $q\leq N-1$, Theorem \ref{jordan} gives $\mu(\{0\})\geq(N-1)/(qN)\geq1/N$, which is the bound of Cameron and Cohen. The next estimate uses the second moment, and a gap in the spectrum. Such a gap need not exist: for instance a rotation by $3\pi/4$ in $D_8^\tau$ contributes the atom $4\sin^2(\pi/8)\in(0,1)$.

\begin{theorem}\label{s4-7}
For a finite transitive quantum group $G\subset S_N^+$, of index $q$, we have:
\begin{enumerate}
\item $\dim(u_{ij}C(G))=q$, for any $i,j$.

\item The law of $\chi$ has weight $1/|G|$ at the point $N$.

\item If $q=1$, then $G$ is classical, acting regularly on itself.

\item If $N\geq2$, and the spectrum of $\chi$ does not meet $(0,1)$, then the law of $\chi$ has weight $\geq(r-1)/N\geq1/N$ at $0$, where $r=h(\chi^2)\geq2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For a projection $p\in C(G)$, the left multiplication by $p$ is an idempotent on $C(G)$, with range $pC(G)$, and so its rank is its trace, which is $|G|h(p)$, by Proposition \ref{s1-1} (2). With $p=u_{ij}$, and $h(u_{ij})=1/N$, this gives the result.

(2) Since $0\leq u_{ii}\leq1$, a vector $\xi$ in the space of a block $Y$ satisfies $\pi_Y(\chi)\xi=N\xi$ precisely when $\pi_Y(u_{ii})\xi=\xi$ for any $i$, and then $\pi_Y(u_{ij})\xi=0$ for $i\neq j$, so $\xi$ spans an invariant subspace, on which $u$ acts by the identity matrix. By irreducibility, $Y$ is then the counit, and so the spectral projection of $\chi$ at $N$ is the counit block, whose Haar measure is $1/|G|$.

(3) Since $d_Y\leq q=1$ for any $Y$, the algebra $C(G)$ is commutative, so $G\subset S_N$ is classical, and since it is transitive of order $N$, it acts regularly.

(4) Consider the polynomial $f(x)=(x-1)(x-N)$, which satisfies $f\leq0$ on $[1,N]$ and $f(0)=N$. Our assumption gives $f(\chi)\leq Np_0$, where $p_0$ is the spectral projection of $\chi$ at $0$, and since $h(\chi)=\dim Fix(u)=1$, we obtain:
$$Nh(p_0)\geq h(f(\chi))=h(\chi^2)-(N+1)h(\chi)+N=r-1$$

Finally, $r=\dim Fix(u^{\otimes2})\geq2$, because the vectors $\sum_ie_i\otimes e_i$ and $\sum_{ij}e_i\otimes e_j$ are fixed, and are linearly independent for $N\geq2$.
\end{proof}

The atom at zero can be computed as well for the deformed Fourier matrices $F_X\otimes_QF_Y$. Here $X,Y$ are finite abelian groups of orders $M,N\geq2$, and $Q$ is a dephased matrix of roots of unity. The matrix has $MN$ rows, and the magic matrix formed by the projections onto the quotients of its rows has rank one entries, so its Hopf image $G_Q$ acts transitively. For $k\in X$ and $e\in Y$, we form the phase matrix
$$W_{ij}=\frac{Q_{i+k,j+e}Q_{ij}}{Q_{i+k,j}Q_{i,j+e}}.$$

The dephasings $(W_{ij}W_{00}/(W_{i0}W_{0j}))_{ij}$ generate a finite group $K_Q$, under entrywise multiplication. The order and Gram formulas for this model are given in \cite{blowup}, and in particular we have $|G_Q|=MN|K_Q|$. We obtain:

\begin{proposition}\label{dita-zero}
For the main character of $G_Q$, the mass at zero satisfies
$$\mu_Q(\{0\})=1-\frac{1}{MN|K_Q|}\sum_{Z\in K_Q}rank(Z)\ \geq\ 1-\frac{1}{\max(M,N)}+\frac{\min(M,N)-1}{|G_Q|}.$$
Equality holds if $\min(M,N)=2$. For $M=2,N=3$ this gives $2/3+1/(6q)$, where the orbit index $q$ ranges over the nonzero Eisenstein norms.
\end{proposition}

\begin{proof}
The Gram formula gives $h(\chi^r)=(MN)^{-1}\mathbb E\,Tr((ZZ^*)^r)$ for $r\geq1$, with $Z$ uniform on $K_Q$. Each positive eigenvalue of $ZZ^*$ carries weight $1/(MN)$ before averaging, and this gives the equality for the mass at zero. The identity phase matrix consists of ones, and has rank one. Every other phase matrix has rank at most $\min(M,N)$, and a dephased matrix of rank one consists entirely of ones. This proves the inequality, and its sharpness with 2 rows or 2 columns.

For $F_2\otimes_QF_3$, the paper \cite{blowup} identifies $q=|K_Q|$ with the norm of the nonzero relation ideal in the Eisenstein integers, and realizes every such ideal. Thus $q$ ranges over the numbers $b^2+bc+c^2$, including $1,3,4,7,9,12$. In particular 6, which is the number of points in this family, does not occur as its orbit index, because an even norm forces $b,c$ both even, and hence is divisible by 4. At $q=3$ and $q=4$ the masses are $13/18$ and $17/24$.
\end{proof}

The mass at zero has as well a finite test, in terms of the ordinary character moments. Here the moments $c_j=h(\chi^j)=\dim Fix(u^{\otimes j})$ are integers, and we put $H_r=(c_{a+b})_{0\leq a,b<r}$. We have:

\begin{proposition}\label{hankel-zero}
For a finite transitive action on at least $2$ points, let $s$ be the first $r\geq1$ for which $H_{r+1}$ is singular. Then $s$ is the number of distinct eigenvalues of $\chi$, and
$$\mu(\{0\})=\frac{1}{(H_s^{-1})_{00}},\qquad s\leq\min\left(|Irr(G)|,\sum_Yd_Y\right).$$
In particular the derangement bound $\mu(\{0\})\geq1/N$ is equivalent to $(H_s^{-1})_{00}\leq N$.
\end{proposition}

\begin{proof}
With weights $w_j>0$ at distinct atoms $x_j$, the matrix $H_r$ is the Gram matrix of $1,x,\ldots,x^{r-1}$ on this weighted set, and its rank is $\min(r,s)$, by Vandermonde interpolation. Among the polynomials of degree less than $s$ with constant term one, the least squared norm is $1/(H_s^{-1})_{00}$, by quadratic minimization. Now $0$ is an atom by Theorem \ref{jordan}, and interpolation gives the minimizing polynomial, equal to zero at all the other atoms, so its squared norm is the mass at zero. Finally, the powers of $\chi$ lie in the character algebra, of dimension $|Irr(G)|$, and in each matrix block there are at most $d_Y$ distinct eigenvalues. This gives both bounds.
\end{proof}

On 4 points, all this can be made explicit. For a rotation $h\in SO_3$ by an angle $\theta$, any lift $\widetilde h\in SU_2$ satisfies $|Tr(\widetilde h)|^2=4\cos^2(\theta/2)=1+Tr(h)$. Thus, by Theorem \ref{s3-pun}, the main character of a twist $H^\sigma\subset S_4^+$ has the law of $1+Tr(h)$, with $h$ uniform on $H$. We obtain:

\begin{proposition}\label{four-laws}
The main characters of the nonclassical transitive subgroups of $S_4^+$ have the following laws, with $\varphi=(1+\sqrt5)/2$ being the golden ratio:
\begin{enumerate}
\item For $S_4^\tau$, the law is $(9\delta_0+8\delta_1+6\delta_2+\delta_4)/24$.

\item For $A_5^\tau$, the law is $(15\delta_0+12\delta_{\varphi^{-2}}+20\delta_1+12\delta_{\varphi^2}+\delta_4)/60$.

\item For $D_{2k}^\tau$ and $DC_k^\tau$, the law is $\frac{1}{4k}\big(2k\,\delta_0+\sum_{j=0}^{2k-1}\delta_{4\cos^2(\pi j/2k)}\big)$.
\end{enumerate}
\end{proposition}

\begin{proof}
By the above formula, we must count the rotations by each angle. The octahedral group consists of the identity, 9 half-turns, 8 rotations by $\pm2\pi/3$, and 6 rotations by $\pm\pi/2$, for which $1+Tr(h)=4,0,1,2$. The icosahedral group consists of the identity, 15 half-turns, 20 rotations by $\pm2\pi/3$, 12 rotations by $\pm2\pi/5$ and 12 rotations by $\pm4\pi/5$, and we have $4\cos^2(\pi/5)=\varphi^2$ and $4\cos^2(2\pi/5)=\varphi^{-2}$. The dihedral rotation group of order $4k$ consists of the $2k$ rotations by the angles $2\pi j/2k$ about the main axis, and of $2k$ half-turns. Finally, the dicyclic actions have the same character laws as the corresponding dihedral actions, by \cite{bb}.
\end{proof}

The program \texttt{exact\_checks.py} recovers these laws, by computing $1+Tr(h)$ over the rotation groups. In particular, we have the following masses at zero, to be compared with the lower bound in Theorem \ref{jordan}, and with the value $1/N=1/4$:
$$\begin{array}{|c|c|c|c|}
\hline
G&|G|&\mu(\{0\})&(N-1)/|G|\\ \hline
S_4^\tau&24&3/8&1/8\\ \hline
A_5^\tau&60&1/4&1/20\\ \hline
D_{2k}^\tau,DC_k^\tau&4k&(2k+1)/(4k)&3/(4k)\\ \hline
\end{array}$$

Thus the derangement bound of Cameron and Cohen holds for every finite transitive action on 4 points. Indeed, for the classical groups this is \cite{cco}, the transitive group duals on 4 points are classical, by \cite{bi2}, and the nonclassical actions are covered by the above table, with the bound being attained by $A_5^\tau$. Observe also that $A_5^\tau$ has the atom $\varphi^{-2}\in(0,1)$, and that the square families have atoms in $(0,1)$ precisely when $k\geq4$, so Theorem \ref{s4-7} (4) applies only to $S_4^\tau$, and to the square families with $k\leq3$. All this suggests the same bound in arbitrary degree:

\begin{question}\label{s4-5}
For every finite transitive $G\subset S_N^+$ with $N\geq2$, does the Haar law of $\chi=\sum_iu_{ii}$ satisfy $\mu(\{0\})\geq1/N$?
\end{question}

By Theorem \ref{jordan} and Theorem \ref{s4-7} (4), a counterexample would have $q\geq N$, and a point of the spectrum of $\chi$ in $(0,1)$. For a given action, Proposition \ref{hankel-zero} computes the mass at zero from finitely many moments.

\section{Quantum orbits of index 5}

For a quantum orbit $O$ of size $m$, we put $q=|G|/m$, and we restrict the rank matrices to $O$. We write $H=C(G)$ and $K=G_{class}$, and we let $K_i$ be the stabilizer of $i$ in $K$. A character $g\in K$ contributes one at $(gi,i)$, so the characters contribute $|K_i|$ at an entry $(j,i)$ with $j\in Ki$, and zero at the other entries of that column.

For each $i$ we record the ranks of the single projection $u_{ii}$, by forming the following representation, where $X$ ranges over the matrix blocks of $H$:
$$V_i=\bigoplus_Xr_X(i)X,\qquad r_X(i)=R_X(i,i).$$

The multiplicity of $X$ in $V_i$ counts the rows selected by $u_{ii}$ in that block. Thus $\dim V_i=q$, and the characters occurring in $V_i$ are exactly the elements of $K_i$, each taken once. As explained in Section 4, $C(G_i)$ keeps precisely the blocks with $r_X(i)=d_X$, so we can read the quantum point stabilizer directly from $V_i$.

We will also use the rows of $R_X$ away from the diagonal. We write $[X:Y]$ for the multiplicity of $Y$ in $X$, and we take tensor products of representations of $H$ by using its coproduct. By taking the $(i,i)$ entry of $R_XR_X^t=R_{X\bar X}$ we obtain the following formula:
$$\sum_{j\in O}R_X(i,j)^2=\sum_Y[X\bar X:Y]r_Y(i)$$

For a column the product is $\bar XX$. The row has sum $d_X$, and each entry is at most $[q/d_X]$, by the regular rank formula.

Let now $O$ be an orbit with $|G|=5|O|$. For a classical action, the 5 summands of $V_i$ are the 5 elements fixing $i$. For a quantum action there are 2 other possibilities, which occur already for the duals of the symmetry group $D_5$ of the pentagon, and of the affine group $F_{20}=\mathbb Z_5\rtimes\mathbb Z_4$. We have:

\begin{proposition}\label{local-five}
At a point $i$ of an orbit of index $5$, we have the following $3$ possibilities for the diagonal and the quantum stabilizer,
$$\begin{array}{|c|l|c|}
\hline
|K_i|&V_i&|G_i|\\ \hline
5&\bigoplus_{g\in K_i}g&5\\ \hline
1&1\oplus U\oplus U'&1\\ \hline
1&1\oplus T&1\\ \hline
\end{array}$$
where $U,U'$ are distinct blocks of degree $2$, and where $T$ has degree $4$.
\end{proposition}

\begin{proof}
Fix $i$. The projections $u_{ji}$ with $j\in O$ sum to $1$, and span a copy of $C(O)$ in $H$. Draw an edge from $X$ to $j$, with multiplicity $R_X(j,i)$. This is the ordinary restriction diagram of $C(O)\subset H$, and its component at the counit is a principal graph, by the coideal construction of Nikshych and Vainerman \cite{nv}. Indeed, this column algebra is a coideal, and their construction takes the crossed product by its dual coideal. Rows and columns are exchanged by the antipode. The 2 sums
$$\sum_jR_X(j,i)=d_X,\qquad\sum_Xd_XR_X(j,i)=5$$
give the positive graph weights $d_X$ at the blocks, and $\sqrt5$ at every point. The index is 5, and the graph is finite. The use of the index 5 classification in this argument arose in joint work with S.~Palcoux.

By the classification of Izumi, Morrison, Penneys, Peters and Snyder \cite{fiveclass}, the finite possibilities come from the following subgroup pairs, with the reversed inclusions also occurring for the last 2:
$$(\mathbb Z_5,1),\quad(D_5,\mathbb Z_2),\quad(F_{20},\mathbb Z_4),\quad(A_5,A_4),\quad(S_5,S_4)$$

For a pair $(P,L)$ the point weights are proportional to the degrees of the irreducible representations of $L$, by the subgroup restriction diagram of Gupta \cite{gupta}. Reversal preserves these weights, since it replaces the odd representations by their duals. In our situation the point weights are equal, and this rules out $A_4$ and $S_4$ as $L$, in either orientation.

In the 3 remaining cases the neighbors of $i$ are the constituents of $C(P/L)$, counted with multiplicity. For $\mathbb Z_5$ we get the 5 characters, for $D_5$ we get $1,U,U'$, and for $F_{20}$ we get $1,T$, as in the table. The only blocks on which $u_{ii}$ has full rank are the indicated characters, and this gives the last column.
\end{proof}

We record now the small amount of group arithmetic from these diagrams that will be needed below. In the dihedral case, the sign character $s$ interchanges the 2 points of the local diagram. Both $U,U'$ restrict to the regular representation of $\mathbb Z_2$, so their columns at $i$ are $e_i+e_{si}$, and $U^2=1\oplus s\oplus U'$, with the same rule after interchanging $U,U'$. In the affine case, the 4 characters form a cyclic group $C$, and $T^2=\bigoplus_{g\in C}g\oplus3T$. These are tensor products in the subgroup models identified above by the classification. With this, we can prove:

\begin{theorem}\label{global-five}
On an orbit of index $5$, the same row of Proposition \ref{local-five} occurs at every point. In the first case all the block sizes of $C(G)$ belong to $\{1,5\}$. In the other $2$ cases $K$ acts regularly on the orbit, and the full lists of blocks, allowing repetitions in the parametrization, are respectively
$$g,\ Ug,\ U'g\qquad{\rm and}\qquad g,\ Tg,$$
with $g\in K$, and with the nonlinear blocks chosen at one point.
\end{theorem}

\begin{proof}
If $|K_i|=5$, the square sum of the row $i$ of $R_X$ counts those $g\in K_i$ for which $gX=X$, so it is $1$ or $5$. A sum of squares equal to $5$ is either 5 ones, or $2^2+1$. The latter would give $d_X=3$, and an entry with $d_XR_X(i,j)=6>5$. Thus the degrees are $1$ and $5$. Since the other 2 rows of Proposition \ref{local-five} contain blocks of degree 2 or 4, the first row occurs everywhere.

We can now assume that $K$ acts freely. A block $X$ of degree $5$ would have 5 ones per column. The column square sum gives $[XV_i:X]=5$, and so $XV_i=5X$, by dimensions. In the dihedral case $XU=XU'=2X$, and the formula for $U^2$ gives $Xs=X$. In the affine case $XT=4X$, and the formula for $T^2$ gives $Xg=X$ for all $g\in C$. In either case the support of each row of $R_X$ would be invariant under a free involution, which is impossible, because this support has odd size, namely 5.

Assume that the affine row occurs at $i$. A block $W$ of degree 2 would have row square sum $1+[W\bar W:T]=1$, which is impossible for a row of sum 2. Thus every diagonal is affine. Between different $K$-orbits, an entry of the regular matrix would express 5 as a sum of 3's and 4's. Thus $K$ is regular. Now fix the row $i$. For every $j$ choose $g$ with $gj=i$. At $(i,j)$ the blocks $g,Tg$ account for $1+4=5$, and since every block has a nonzero entry in this row, the list is complete.

In the remaining case, write $U_j,U'_j$ for the pair at $j$. For any block $W$ of degree 2, its row square sum at $j$ is at least 2. Since $W\bar W$ has dimension 4 and contains the unit once, it contains exactly one member of this pair. Taking $W=U_i$ shows that $U'_i$ belongs to every pair. Its square determines the other member and $s$, so the pair is common to all the points. At $(gi,i)$ the blocks $g,Ug,U'g$ fill the entry. A block of degree 4 would need a character at each occupied entry, and all these entries are already full.

Finally, a block $Y$ of degree 3 would have 3 ones per row, and its square sum gives:
$$[Y\bar Y:U]+[Y\bar Y:U']=2$$

Both $U$ and $U'$ have an entry at $(si,i)$, so the rows of $R_Y$ at $i,si$ meet in some column. At that column, $Y$ and $sY$ both occur in row $i$, so $sY=Y$, by the bound $3+3>5$. But this would make each 3-element column support invariant under $s$. Thus only the degrees 1 and 2 remain, and an entry between distinct $K$-orbits would express 5 as a sum of 2's. This proves regularity, and the stated list.
\end{proof}

For $\widehat\Gamma$, a cyclic subgroup $L\subset\Gamma$ gives a Fourier orbit of size $|L|$, and on this orbit $r_X(i)$ is the multiplicity of the trivial character in $X|_L$, as follows by averaging over $L$. We can add Fourier orbits for further generators, in order to make the action faithful. The reflections in $D_5$ give the second row of the table, on 2 points, and the complements to $\mathbb Z_5$ in $F_{20}$ give the third row, on 4 points, and in both examples 2 such orbits suffice for faithfulness. The dual of the dicyclic group of order 20 realizes as well the second row, by using 2 generating cyclic subgroups of order 4. The program \texttt{index\_examples.py} computes the rank matrices and the diagonals in these examples. We have the following consequence of our results:

\begin{corollary}\label{five-four-points}
A transitive $G\subset S_4^+$ of order $20$ has
$$C(G)\simeq\mathbb C^4\oplus M_2(\mathbb C)^{\oplus4},$$
and its $4$ classical elements act regularly.
\end{corollary}

\begin{proof}
Theorem \ref{s3-1} gives $D_{10}^\tau$ and $DC_5^\tau$. In either square presentation, the algebra is the direct sum of 2 algebras generated by 2 involutions. Their product is inverted by either involution, so its eigenvalues come in inverse pairs, and the irreducible blocks have degree at most 2. A classical subgroup of $S_4$ cannot have order 20. Thus Theorem \ref{global-five} puts us in the dihedral case, with 4 characters acting regularly, and the blocks of degree 2 account for the remaining dimension 16.
\end{proof}

There is a smallest transitive example of the affine row. Here $K$ acts regularly, and contains the 4 characters occurring in $T^2$, so the degree is divisible by 4. Degree 4 is excluded by Corollary \ref{five-four-points}, and degree 8 is attained, as follows. In $F_{20}$, take the 2 following maps of $\mathbb F_5$:
$$g_0(x)=2x,\qquad g_1(x)=2x-1$$

These maps have order 4, and $g_1g_0^{-1}$ is a nonzero translation, so they generate $F_{20}$. Also, conjugation by $x\to1-x$ interchanges them. Thus the crossed coproduct of Theorem \ref{promote} acts faithfully and transitively on 8 points, and has order 40. Its function algebra consists of 2 copies of $\mathbb C[F_{20}]$, which has a block of degree 4. Thus its index is 5, and its diagonals are affine. In general, we have the following question:

\begin{question}\label{q-affine}
Up to relabeling the points, which faithful transitive actions of index $5$ have a block of degree $4$ in $C(G)$?
\end{question}

Taking the product of the above 8-point example with the regular action of a group of order $r$ gives degree $8r$, and index 5. The degree 12 is the first multiple of 4 above the minimum that this construction does not reach.

\section{Quantum orbits of index 6}

Suppose now that $|G|=6|O|$. The new feature is a block of degree 2 which can occur twice at a point. In that case $u_{ii}$ is the identity on the whole block, and the quantum stabilizer is larger than its classical subgroup. We have the following classification:

\begin{theorem}\label{local-six}
For an orbit of index $6$, the possibilities at a point $i$ are as follows,
$$\begin{array}{|c|l|c|l|}
\hline
|K_i|&V_i&|G_i|&\text{example}\\ \hline
6&\bigoplus_{g\in K_i}g&6&\text{classical stabilizer of order }6\\ \hline
3&(\bigoplus_{g\in K_i}g)\oplus Y&3&(A_4,\mathbb Z_2)\\ \hline
2&1\oplus s\oplus X&2&S_4^\tau\subset S_4^+\\ \hline
2&1\oplus s\oplus Z\oplus Z'&2&(D_6,\mathbb Z_2)\\ \hline
2&1\oplus s\oplus2Z&6&(S_3,1)\\ \hline
1&1\oplus Z\oplus Y&1&(S_4,\mathbb Z_4)\\ \hline
\end{array}$$
where $s$ has order $2$, the degrees of $Z,Z',Y,X$ are $2,2,3,4$, and $Z\ne Z'$. A pair $(\Gamma,L)$ denotes the Fourier orbit of $L$ for $\widehat\Gamma$.
\end{theorem}

\begin{proof}
The characters at $i$ form $K_i$, and contribute $|K_i|$ to the sum $6$. A block which occurs once and is the only one of its degree in $V_i$ is self-dual, because $R_{\bar X}=R_X^t$. Multiplication on either side by $g\in K_i$ preserves its diagonal entry, so $gX=Xg=X$. If $|K_i|=4$, the other summand must be a block $Z$ of degree 2. Then $Z\bar Z$ contains all the 4 elements of $K_i$. But the row $i$ of $R_Z$ has a one on the diagonal, and just one other one, so its square sum is 2, a contradiction. Also, 5 characters would leave a single dimension, which could only be another character.

The only remaining partition missing from the table is $1\oplus T$, with $d_T=5$. In this case, for any block $W$, the row square sum at $i$ would be $1+[W\bar W:T]$, which is too small for the degrees 2 and 3. A block of degree 4 would need 2 more units at an occupied entry of row $i$, whereas at most one character is available. Thus the degrees 2, 3 and 4 are absent. Now $R_T$ has 5 ones per row, so $[T^2:T]=4$. The 5 remaining dimensions of $T^2$ include the unit, and must all be characters. These characters are distinct, because $[T\bar T:g]=[gT:T]$, and they form the group of order 5 fixing $T$. But Izumi's theorem in \cite{izu} for the rules $T^2=\bigoplus_gg\oplus(|K[T]|-1)T$, with $K[T]=\{g:gT=T\}$, requires $|K[T]|+1$ to be a prime power, and this excludes $|K[T]|=5$.

For the stabilizer, we keep the blocks on which $u_{ii}$ has full rank. In the fifth row this gives $\mathbb C^2\oplus M_2(\mathbb C)$, and in every other row only the classical stabilizer survives. To check the examples, restrict the ordinary representations of $\Gamma$ to $L$, and count the fixed vectors. In $A_4$ the involution fixes one vector in the representation of degree 3. A reflection in $D_6$ fixes one line in each of its 2 representations of degree 2. For $S_3$ the chosen orbit is a single point, and $V_i$ is the regular representation. A 4-cycle in $S_4$ fixes a line in the representation of degree 2, and a line in the sign twist of the standard representation. Finally, the block of degree 4 of $S_4^\tau$ has rank one in every entry, and the 8 characters act as the symmetries of the square. These give every row.
\end{proof}

The same table gives the corners $u_{ii}Hu_{ii}$. For instance their dimensions in the 3 rows with $|K_i|=2$ are $3,4,6$, because a diagonal rank $r$ contributes $r^2$. For a group dual there is a direct way of seeing the difference. On the Fourier orbit of $L\subset\Gamma$ we have
$$u_{ii}=\frac{1}{|L|}\sum_{a\in L}a,\qquad G_i=\widehat{\Gamma/\langle\!\langle L\rangle\!\rangle},$$
where the denominator is the normal subgroup generated by $L$. Indeed, $au_{ii}=u_{ii}$ for $a\in L$, so setting $u_{ii}=1$ kills $L$, and killing $L$ gives $u_{ii}=1$. For instance, take $\Gamma=S_3\times\mathbb Z_d$, and $L=\mathbb Z_d$ in the second factor. On this $d$-point orbit, the quantum stabilizer is $\widehat{S_3}$, with 2 classical elements, for every $d\geq2$. As before, Fourier orbits for the remaining generators complete the faithful action.

Let us now determine the column of the block of degree 2 in the last row. We have:

\begin{lemma}\label{six-z}
If $K_i=1$ and $V_i=1\oplus Z\oplus Y$ at index $6$, then
$$Z^2=1\oplus s\oplus Z,\qquad R_Ze_i=e_i+e_{si},$$
for a character $s$ of order $2$.
\end{lemma}

\begin{proof}
The 2 ones in row $i$ of $R_Z$ give $[Z^2:Z]+[Z^2:Y]=1$, so the possibilities are $Z^2=1\oplus Y$ and $Z^2=1\oplus s\oplus Z$. To distinguish them, we put $p=u_{ii}$, and we give $V_i$ its convolution product, by realizing it as follows:
$$B_i=\{f\in H^*:f(pa)=f(a),\ \forall a\in H\}$$

Indeed, $B_i$ is the dual of $pH$, and the $r_X(i)$ rows of $pH$ in the $X$-block give that many copies of $X$, under $(af)(t)=f(ta)$. The identities $(p\otimes1)\Delta(p)=(1\otimes p)\Delta(p)=p\otimes p$ and $S(p)=p$ give closure under convolution and involution. Also, $\widehat\Delta(B_i)\subset B_i\otimes H^*$, because $f(pab)=f(ab)$. Thus any invariant unital $*$-subalgebra $A\subset B_i$ is a right coideal. By Skryabin's freeness theorem \cite{skry}, $B_i$ with this coproduct is free as a right $A$-module. In particular $\dim A$ divides 6.

In the principal graph used at index 5, the first 2 steps from the root now give $1\oplus Z\oplus Y$. The complement of the unit is reducible, so by the results of Liu, Morrison and Penneys \cite{sixsub} at index 6, we have a proper intermediate subfactor. The correspondence of Nikshych and Vainerman \cite{nv} gives then a proper invariant unital $*$-subalgebra of $B_i$. Indeed, $B_i$ is the coideal dual to the row $D=span_ju_{ij}$, given by $f(da)=\varepsilon(d)f(a)$ for $d\in D$. Of the 2 possible dimensions $1+2$ and $1+3$, only the former divides 6. Thus $1\oplus Z$ is a copy of $\mathbb C^3$.

If $Z^2=1\oplus Y$, the multiplication in this subalgebra would give a scalar square for every element of the plane $Z\subset\mathbb C^3$. But such triples lie on the 4 lines spanned by $(1,\pm1,\pm1)$. Thus $Z^2=1\oplus s\oplus Z$. By duality, $s^2=1$ and $sZ=Zs=Z$, and the 2 points of $R_Ze_i$ are $i,si$, because $s$ moves $i$.
\end{proof}

If $K$ acts freely, we can follow these columns around the whole quantum orbit. In this case all the diagonals are of the form $V_i=1\oplus Z_i\oplus Y_i$, by Theorem \ref{local-six}, and Lemma \ref{six-z} applies at every point. The point is that the block of degree 2, and the involution $s$ as well, do not depend on the point, and we have the following result:

\begin{theorem}\label{six-free}
If $K$ acts freely on an orbit $O$ of index $6$, the same block $Z$ of degree $2$ occurs at every diagonal. There is an involution $s\in K$ such that $R_Ze_i=e_i+e_{si}$ and $Z^2=1\oplus s\oplus Z$, at every point. At most $2$ different blocks of degree $3$ occur on the diagonals. The column of the one occurring at $i$ contains $i$, and $2$ distinct points outside $Ki$. In particular $O$ contains at least $2$ classical orbits.
\end{theorem}

\begin{proof}
Fix $i$, and write $V_i=1\oplus Z\oplus Y$. By Lemma \ref{six-z}, the row square sum for $Z$ at any $j$ is $1+r_Z(j)\geq2$. Thus $Z$ occurs everywhere, and its square determines the same $s$.

Put $a=[Y^2:Z]$ and $b=[Y^2:Y]$. The diagonal one leaves 2 units in the row of $R_Y$, so $1+a+b$ is 3 or 5. If $a=0$, the multiplication would preserve $1\oplus Y$ in $B_i$. The involution preserves it too, because $Y$ is self-dual and occurs once, and this gives the excluded dimension 4. Now $a=[YZ:Y]\leq2$ and $1+2a+3b\leq9$, which leaves $(a,b)=(2,0)$ or $(1,1)$. In the first case $YZ=2Y$, so $YZ^2=4Y$, and this would imply $Ys=Y$. But the row at $i$ has 3 ones, and cannot be invariant under a free involution.

Thus $a=b=1$, and $Y^2$ still has 3 dimensions to account for. The full set of its characters is the group fixing $Y$ on the left. This group acts freely on the 3 points in $R_Ye_i$, so its order divides 3. On the other hand, the remaining 3 dimensions can contribute zero, one or 3 further characters, giving a total of $1,2$ or $4$. Thus only $1$ is possible, and we obtain:
$$Y^2=1\oplus Z\oplus Y\oplus Y'$$

Here $Y'$ is a different self-dual block of degree 3. At any $j$, writing $Y_j$ for the diagonal block of degree 3 there, the row square sum of $R_Y$ is $2+[Y^2:Y_j]\geq3$, so $Y_j$ is $Y$ or $Y'$. Finally, translating $V_i$ to $(gi,i)$ uses all the 6 dimensions, with $g,gZ,gY$. If $R_Y(gi,i)>0$ then $gY=Y$, which forces $g=1$, as just proved.
\end{proof}

When all the diagonal blocks of degree 3 are the same, their products have an ordinary group description, as follows:

\begin{proposition}\label{six-uniform}
In the setting of Theorem \ref{six-free}, assume that the same $Y$ occurs at every point. Then $1,s,Z,Y,sY$ have the tensor product rules of the irreducible representations of $S_4$, and the off-diagonal entries of $R_Y$ pair the classical orbits in $O$.
\end{proposition}

\begin{proof}
Conjugating the diagonal by $g\in K$ gives $gYg^{-1}=Y$. Write $R_Ye_i=e_i+e_k+e_l$, and, for the next calculation, abbreviate $R_Xe_j$ to $Xe_j$. From the formula for $Y^2$ we get:
$$Ye_k+Ye_l=2e_i+e_{si}+Y'e_i$$

Choose $k$ such that $e_{si}$ occurs in $Ye_k$. By symmetry, $e_k$ occurs in $Ye_{si}=sYe_i$, so $k=sl$. The column $Ye_k$ already contains $e_k,e_i,e_{si}$, and has sum 3. By applying $s$ we obtain $Ye_l$, and substitution gives $Y'e_i=e_{si}+e_k+e_l$. The unique block of degree 3 at $(si,i)$ is $sY$, so $Y'=sY$. These columns join $Ki$ to $Kk$, and back, and translation by $K$ gives the assertion for the entire orbits.

Finally, $[YZ:Y]=[Y^2:Z]=1$. Since $Zs=Z$, the product $YZ$ contains $Ys$ as well, and these 2 summands exhaust its dimension. With $V=sY=Ys$ we have
$$YZ=ZY=Y\oplus V,\qquad Y^2=V^2=1\oplus Z\oplus Y\oplus V,$$
and $YV=s\oplus Z\oplus Y\oplus V$. Together with the formulas for $s,Z$, these are the ordinary $S_4$ rules.
\end{proof}

For $\widehat{S_4}$, take the Fourier orbit of a 4-cycle. The 2 linear characters give 2 classical orbits on its 4 points. For $\widehat{GL_2(3)}$, take a cyclic subgroup of order 8. Its image in $PGL_2(3)=S_4$ is generated by a 4-cycle, so the same 5 representations are obtained by pullback, and here the 2 linear characters give 4 classical orbits on the 8 points. The program \texttt{index\_examples.py} checks the ranks in these examples, and in both small index tables, and checks the above product rules for $\widehat{S_4}$ and $\widehat{GL_2(3)}$.

There is a restriction in the opposite direction, when some classical stabilizer has order 3, as follows:

\begin{proposition}\label{six-order-three}
Assume that $|K_j|=3$ and $V_j=(\bigoplus_{g\in K_j}g)\oplus Y$. Then $|K_i|$ is $3$ or $6$, everywhere on $O$. Every block $W$ of degree $2$ has $W\bar W=1\oplus Y$. If $Y$ occurs in $Y^2$, then $K_j$ fixes every point of $O$.
\end{proposition}

\begin{proof}
All the 3 characters in $K_j$ fix $Y$, on both sides. For a block $W$ of degree 2, its row square sum at $j$ is 2 or 4. The characters of $K_j$ fixing $W$ contribute either one or 3 to this sum. But 3 would leave no room for $Y$ in $W\bar W$, and give the impossible square sum 3. Thus $Y$ occurs, and $W\bar W=1\oplus Y$. In particular, if such a $W$ exists, then $1+r_Y(i)\geq2$ at every point. This excludes all the 3 rows with $|K_i|=2$. At a point with trivial stabilizer, the diagonal block $Z$ would instead have $Z^2=1\oplus s\oplus Z$, by Lemma \ref{six-z}. If there is no block of degree 2, the only further case to exclude is $V_i=1\oplus s\oplus X$, with $d_X=4$. The row square sum for $Y$ there is:
$$1+[Y^2:s]+[Y^2:X]\geq3$$

As $Y^2$ already contains the 3 characters of $K_j$, the block $X$ can occur at most once. Thus both $s$ and $X$ occur. But then the characters in $Y^2$ would contain the group generated by $K_j$ and $s$, of order at least 6, leaving fewer than 4 dimensions for $X$.

At $j$ the row square sum for $Y$ is 3 or 5, and equals $3+[Y^2:Y]$. If $Y$ occurs, this gives $Y^2=\bigoplus_{g\in K_j}g\oplus2Y$. At any $i$ with $|K_i|=6$, the square sum is then $|K_i\cap K_j|\geq3$. At a point with $|K_i|=3$, the square sum is $|K_i\cap K_j|+2r_Y(i)$. If the intersection were trivial, the lower bound 3 would force $r_Y(i)=1$, so $K_i$ would fix $Y$, whose full stabilizer is $K_j$, by the decomposition of $Y^2$. Thus $K_j\subset K_i$, in both cases. For the 2-point Fourier orbit of $\widehat{A_4}$, all the 3 characters do indeed fix both points.
\end{proof}

We can further restrict the possible variation in the free case. Recall that the block $Z$ of degree 2 is common to all the points, and that there are at most 2 labels of degree 3. We have:

\begin{proposition}\label{mixed-six}
Assume that $K$ acts freely on an orbit of index $6$, and that $2$ distinct blocks $Y,Y'$ of degree $3$ occur on its diagonals. Then $Y'=sY=Ys$, where $s$ is the involution determined by $Z^2=1\oplus s\oplus Z$, and $s$ is central in $K$. The $5$ blocks $1,s,Z,Y,Y'$ have the product rules of the irreducible representations of $S_4$.
\end{proposition}

\begin{proof}
Applying the proof of Theorem \ref{six-free}, first at a $Y$-point, and then at a $Y'$-point, gives:
$$Y^2=(Y')^2=1\oplus Z\oplus Y\oplus Y'$$

Both labels are self-dual, so $YY'$ contains $Y$ and $Y'$ once each, by reciprocity. Moving the outer factors across an intertwiner gives:
$$\dim End(YY')=\dim Hom(Y^2,(Y')^2)=4$$

Thus the remaining 3 dimensions of $YY'$ must consist of 2 distinct simple summands, because their squared multiplicities sum to 2, and their degrees are 1 and 2. The character summand gives $Y'=gY$ by duality, with $g$ unique, because no nonidentity character fixes $Y$ on the left.

Conjugating by a character permutes the 2 diagonal labels. If $gYg^{-1}=Y'$, then $Yg^{-1}=Y$, which is impossible, because the right stabilizer is also trivial, by self-duality. Thus $gY=Yg$, and $Y'=\bar Y'$ now gives $g=g^{-1}$. Left multiplication by $g$ exchanges the labels. Conjugating this exchange by any $h\in K$ gives another character exchanging them, and uniqueness gives $hgh^{-1}=g$.

We identify $g$ by pairing each $i$ with $gi$. The matrix $R_Y$ is symmetric, has row sum 3, and commutes with this pairing. We write $A$ for its induced matrix on the pairs, obtained by summing the 2 columns of each pair, at one representative row. Its symmetry follows from the fact that all the pairs have size 2. Its diagonal entries are one. Indeed, the 2 entries being added are the diagonal ranks of $Y$ and $gY$, and exactly one of them occurs at the point. Thus $B=A-I$ has integer entries $\geq0$, zero diagonal, and row sum 2. Writing $S$ for the permutation induced by $s$ on the pairs, the formula for $Y^2$ and $R_Z=I+R_s$ give:
$$A^2=2I+S+2A,\qquad B^2=3I+S$$

If $s\ne g$, the freeness of $K$ implies that $s$ fixes no pair, so each diagonal entry of $B^2$ would be 3. But the sum of the squares in a row with sum 2 is 2 or 4. Thus $g=s$.

Finally, $[YZ:Y]=[Y^2:Z]=1$, and $Zs=Z$ implies that $YZ$ also contains $Ys=Y'$. These exhaust its 6 dimensions. Duality gives $ZY=YZ$, and multiplication by $s$ gives $YY'=s\oplus Z\oplus Y\oplus Y'$. Together with $Z^2$ and the 2 squares, these are the asserted product rules.
\end{proof}

The duals of $S_4$ and $GL_2(3)$ above have each a single label of degree 3 on the diagonal, and the product table of the 5 blocks is the same when both labels occur. In general, we have the following question:

\begin{question}\label{six-question}
Can both blocks of degree $3$ occur on the diagonals of a single quantum orbit of index $6$ on which $G_{class}$ acts freely?
\end{question}

Since $sY=Ys$, the permutation matrix $R_s$ commutes with $R_Y$, so $i$ and $si$ carry the same diagonal label. Thus, in a mixed example, the 2 labels would have to occur on different pairs.

\section{Duality, orbits and orbitals}

In this section we discuss the dual point of view, where $G$ is replaced by its dual $\widehat{G}$, given by $C(\widehat{G})=C(G)^*$, with multiplication $\varphi\psi=(\varphi\otimes\psi)\Delta$, involution $\varphi^*(x)=\overline{\varphi(S(x)^*)}$, comultiplication $\widehat{\Delta}(\varphi)(x\otimes y)=\varphi(xy)$, and antipode $\widehat{S}(\varphi)=\varphi\circ S$. The condition $G\subset S_N^+$ can be formulated in terms of $\widehat{G}$, as follows:

\begin{proposition}\label{s5-1}
Let $u\in M_N(C(G))$ be a unitary corepresentation of a finite quantum group $G$, and consider the associated representation of $C(\widehat{G})$:
$$\pi:C(\widehat{G})\to M_N(\mathbb C)\quad,\quad\varphi\to(\varphi(u_{ij}))_{ij}$$
Then $u$ is a magic matrix precisely when the following conditions hold, where $\xi$ is the all-one vector, and where $m:\mathbb C^N\otimes\mathbb C^N\to\mathbb C^N$ is the multiplication:
$$\pi(\varphi)\xi=\pi(\varphi)^t\xi=\varphi(1)\xi\quad,\quad\pi(\widehat{S}\varphi)=\pi(\varphi)^t\quad,\quad m(\pi\otimes\pi)\widehat{\Delta}(\varphi)=\pi(\varphi)m$$
In other words, $u$ is magic when $\mathbb C^N$ is a $C(\widehat{G})$-module algebra, preserving the counting measure, and compatible with the involution.
\end{proposition}

\begin{proof}
The first conditions mean that the row and column sums of $u$ are 1. The second condition means that $\varphi(u_{ji}^*)=\varphi(u_{ji})$ for any $\varphi$, so that $u_{ji}=u_{ji}^*$. As for the last condition, applied to $e_i\otimes e_j$, it reads $\sum_k\varphi(u_{ki}u_{kj})e_k=\delta_{ij}\sum_k\varphi(u_{ki})e_k$, which means that $u_{ki}u_{kj}=\delta_{ij}u_{ki}$. Thus the conditions mean that $u$ is formed by projections, with sums 1 on the rows and columns, as desired. See \cite{mon} for module algebras.
\end{proof}

The dual algebra $C(\widehat{G})$ is the convolution algebra of $G$, and its irreducible representations are the irreducible corepresentations of $G$. For the dual Cayley question, the relevant condition on a module is inner faithfulness, meaning that its kernel contains no nonzero Hopf ideal. Equivalently, the coefficients of the corresponding coaction generate $C(G)$. In particular, any $C(\widehat E_4)$-action on $\mathbb C^N$ satisfying the above conditions has a nonzero Hopf ideal in its kernel, because an inner faithful one would produce a faithful quantum permutation action of $E_4$, excluded by Theorem \ref{s2-2}. The same argument applies to $E_n$ for all $n\geq4$ which are prime powers, by Theorem \ref{composite-cayley}.

Regarding now the orbitals, following \cite{lmr}, consider the relations on $\{1,\ldots,N\}^k$ given by:
$$(i_1,\ldots,i_k)\sim_k(j_1,\ldots,j_k)\iff u_{i_1j_1}\ldots u_{i_kj_k}\neq0$$

At $k=1$ we obtain the orbits, and at $k=2$, by \cite{lmr}, we have an equivalence relation, whose classes are called orbitals, and which form a coherent configuration. At $k=3$ transitivity can fail, as shown by McCarthy \cite{mc1}, with the Kac--Paljutkin quantum group.

The 2 exceptional twists on 4 points give different answers. We index the 4 points by the Klein group $V$, in additive notation. For words $I=(i_1,\ldots,i_k)$ and $J=(j_1,\ldots,j_k)$, adjacent orthogonality requires $i_l=i_{l+1}$ precisely when $j_l=j_{l+1}$, for $1\leq l<k$. Following McCarthy \cite{mc2}, we say that an action has free $k$-orbitals when this necessary condition suffices. We have:

\begin{theorem}\label{pauliorb}
The twist $A_5^\tau\subset S_4^+$ has free $k$-orbitals, for every $k\geq1$. In particular, $\sim_k$ is an equivalence relation with $2^{k-1}$ classes. For $S_4^\tau\subset S_4^+$ the relation $\sim_3$ fails to be transitive.
\end{theorem}

\begin{proof}
Let $H\subset SO_3$ contain the 3 coordinate half-turns, and let $c_a$ with $a\in V$ be the unit quaternions $1,\mathbf i,\mathbf j,\mathbf k$, indexed up to sign. In the Pauli model, the image of $u_{ab}$ at $h\in H$ is the rank one projection on $c_axc_b^*$, with $x\in SU_2$ being a lift of $h$, in $M_2(\mathbb C)$ with its normalized trace scalar product. These evaluations together are faithful on $C(H^\tau)$, because the twist embedding of \cite{bb} is natural with respect to restriction from $SO_3$ to $H$ containing $V$. To see the 4-point formula explicitly, let $L,R$ denote the left and right multiplications. For $g_{rs}=\langle e_r,he_s\rangle$ in the 3-axis basis we have:
$$P_x=\frac{1}{4}\sum_{s\in V}L_{xc_sx^*}R_{c_s^*}=\frac{1}{4}\left(1+\sum_{r,s\ne0}g_{rs}L_{c_r}R_{c_s^*}\right)$$

The first expression averages a Klein group action whose fixed vectors are the scalar multiples of $x$, because the Pauli matrices have scalar commutant. Conjugating by $L_{c_a}R_{c_b^*}$ gives $P_{c_axc_b^*}$. On the right, this multiplies each $(r,s)$ term by the corresponding 2 Klein characters. This is exactly the Fourier transform of the twisted rotation matrix in the 4-point basis, giving the model of \cite{bc}.

The product of projections on a sequence of unit vectors is nonzero exactly when consecutive vectors have nonzero scalar product. For consecutive pairs $(a,b),(c,d)$, set $r=a+c$ and $s=b+d$. By moving the quaternion factors inside the trace, the absolute scalar product is $1$ for $r=s=0$, is $0$ when exactly one of $r,s$ vanishes, and otherwise equals
$$|\langle e_r,he_s\rangle|,$$
where $e_r,e_s$ are unit vectors on the corresponding half-turn axes. Indeed, up to sign the trace is the normalized trace of $c_rxc_s^*x^*$, and conjugation by $x$ on the imaginary quaternions is the rotation $h$.

For $H=A_5$, take $h$ outside the normalizer of $V$. Each involution of $A_5$ is a double transposition, with centralizer its unique Klein group. Thus $V$ and $hVh^{-1}$ intersect trivially, and no nonidentity element of one commutes with a nonidentity element of the other. Since perpendicular axes give commuting half-turns, all the 9 scalar products above are nonzero, for this same $h$. Thus this one evaluation detects every word satisfying adjacent orthogonality. The classes are indexed by the set of positions with equal adjacent letters, and all the $2^{k-1}$ sets occur.

For $H=S_4$, take the octahedral rotation group of the cube. In cubic coordinates $e_1,e_2,e_3$, use the nonnormal Klein group with axes $z=e_3$, $t=(e_1+e_2)/\sqrt2$, and $(e_1-e_2)/\sqrt2$, and write as well $z,t$ for the corresponding labels in $V$. Consider the following 3 words:
$$I=(0,z,0),\qquad J=(0,t,0),\qquad K=(0,z,z+t)$$

Let $h$ cycle $e_1,e_2,e_3$, in this order. Its entries in positions $(z,t),(t,z),(t,t)$ have absolute values $1/\sqrt2,1/\sqrt2,1/2$, and this gives $I\sim_3J$ and $J\sim_3K$. For $I\sim_3K$ we would need nonzero entries in positions $(z,z)$ and $(z,t)$, at a common rotation. But a cube rotation sends $z$ to a signed coordinate vector, so the first entry forces $hz=\pm z$, and then the second entry is zero. The faithfulness of the evaluations gives $I\not\sim_3K$.
\end{proof}

Thus in the 4-point case, a proper finite quantum subgroup already has free orbitals, in the sense of McCarthy \cite{mc2}. Its classical subgroup is $A_4$, so it does not contain $S_4$.

For the remaining dihedral and dicyclic actions, we use the quantum symmetry group of the square. We label the vertices $(i,a)$ with $i,a\in\mathbb Z_2$, the index $i$ labeling a pair of opposite vertices, and $a$ labeling a vertex in this pair. The presentations in \cite{bb} give a particularly short description of the blocks, as follows:

\begin{lemma}\label{square-sectors}
For $D_{2k}^\tau$ and $DC_k^\tau$, put $e=1$ and $e=-1$, respectively. Their common order is $4k$. In their $4$-point actions the function algebra is the direct sum of $2$ algebras, labeled by $t\in\mathbb Z_2$. In the summand $t$, the coordinates vanish unless $j=i+t$, and then $u_{ia,jb}=(1+(-1)^{a+b}s_i)/2$, where $s_0,s_1$ are self-adjoint involutions with $(s_0s_1)^k=\eta_t$, where $\eta_0=1$, $\eta_1=e$. These are the defining relations in each summand.
\end{lemma}

\begin{proof}
The magic matrix of the square commutes with the permutation interchanging opposite vertices. Thus its $(i,j)$ block has the form $\left(\begin{smallmatrix}p&q\\q&p\end{smallmatrix}\right)$, with $pq=0$. The 4 block sums form a $2\times2$ magic matrix, and its 2 projections are central, because they act as the identity or zero on each block. They separate the 2 possibilities $j=i+t$. The signed differences $v_{ij}=p-q$ are the cubic generators of the square presentation $A_h(2)$ in \cite{bb}. In a nonzero block the difference is a self-adjoint involution, with unit the central projection of that summand. Write $s_0,s_1$ for the 2 such differences. The relations of $A(k,e)$ in \cite{bb} identify the alternating words of length $k$ starting with $s_0$ and $s_1$, with scalar $1$ in the first summand, and $e$ in the second. Multiplication by the inverse of the second word gives $(s_0s_1)^k=\eta_t$, for either parity of $k$.
\end{proof}

Let us explain why the square presentation applies to the action, and not only to the abstract Hopf algebra. In the nonclassical square families, all the irreducible corepresentations have degree at most 2, by the coalgebra decomposition in \cite{bb}. For any faithful transitive 4-point action, the permutation corepresentation contains the unit once. If its other 3 dimensions were all characters, its coefficients would generate a group algebra, and such a group dual cannot act faithfully and transitively on 4 points unless it is classical, by \cite{bi2}. Thus there is exactly one further character $a$, and a 2-dimensional summand. In $\mathbb C^4$, an eigenvector $f$ for $a$ has $f^*f$ fixed, and hence scalar. Its conjugate spans the same line, by uniqueness of the nontrivial character and self-duality of the action, so we can take $f=f^*$ with $f^2=1$. The mean of $f$ is zero, so its 2 level sets have 2 elements each. The span of $1,f$ is invariant, and the projection onto it is half the sum of the identity and of the permutation interchanging the 2 vertices in each pair. Thus the action preserves the opposite pair permutation, and the proof of the quotient classification in \cite{bb} gives the above $A(k,e)$ relations on the signed differences of this action.

For the 2 exceptional twists, the classical subgroups have orders 8 and 12, so their 4-point permutation images both contain the regular Klein subgroup of $S_4$. Untwisting along this Klein subgroup identifies the action with a subgroup of $SO_3$ containing the 3 coordinate half-turns, by \cite{bb}. The group of order 24 or 60 obtained in this way has an irreducible representation of degree 3, so it is octahedral or icosahedral. In the octahedral case the Klein subgroup must be nonnormal, by Theorem \ref{weyl-normal}. All such Klein subgroups are conjugate in the octahedral group, and all the Klein subgroups of the icosahedral group are conjugate as well. Thus an ambient rotation matching 2 such pairs can be chosen to permute the 3 half-turn axes, and the corresponding Pauli support tests agree, up to relabeling.

In order to determine the higher orbitals of the square families, we use their rank one projections. For a rank one model, a product of projections is nonzero exactly when consecutive lines have nonzero inner product. We apply this test in the irreducible blocks of the function algebra, so every surviving product is detected. Write a word of vertices as $I=((i_r,a_r))_{r=1}^l$. Each step records whether the vertex stays fixed, moves to its opposite, or changes to the other pair. We have:

\begin{theorem}\label{square-orbitals}
In the $4$-point actions of $D_{2k}^\tau$ and $DC_k^\tau$ with $k\geq3$, we have $I\sim_lJ$ precisely when the $2$ words have the same sequence of steps, among the $3$ steps above. In particular $\sim_l$ is an equivalence relation with $3^{l-1}$ classes, for every $l\geq1$.
\end{theorem}

\begin{proof}
We use the 2 summands of the square presentation in Lemma \ref{square-sectors}. Write $J=((j_r,b_r))$. Nonvanishing first requires $j_r=i_r+t$, with the same $t$ throughout. Whenever $i_r=i_{r+1}$, the 2 successive projections come from the same involution, so $a_r+b_r=a_{r+1}+b_{r+1}$ in $\mathbb Z_2$. These are exactly the conditions on the recorded steps.

Conversely, for either $t$ there is a nonreal root of $z^k=\eta_t$, because $k\geq3$. In its 2-dimensional block the 2 involutions do not commute, so no eigenline of one is orthogonal to an eigenline of the other, because in dimension 2 one such orthogonality would make both eigenbases coincide. At an unchanged pair the prescribed signs select the same line. Thus all the adjacent inner products are nonzero, in this one block. Since every sequence of steps occurs, this gives the count.
\end{proof}

The program \texttt{exact\_checks.py} tests the projection word supports up to length 4, for both square families, with $k=3,4,5,6$. The classical actions give equivalence relations in all degrees. Together with the icosahedral, octahedral and Kac--Paljutkin calculations, this shows that among the finite transitive 4-point actions, only $KP$ and $S_4^\tau$ fail to give an equivalence relation at degree 3.

There is also a test for the orbitals on ordered pairs for a complex Hadamard matrix $H\in M_N(\mathbb C)$, with rows $R_1,\ldots,R_N$. For the Hopf image of its rank one model, the orbitals on ordered pairs are the connected components of the graph joining $(i,j)$ to $(a,b)$ when $\langle R_i/R_j,R_a/R_b\rangle\ne0$. Indeed, a color matrix is preserved precisely when the mismatched products of 2 coordinate projections vanish. In the model, the test for $u_{ia}u_{jb}$ is the scalar product of $R_i/R_a$ and $R_j/R_b$, which is the same sum of products of 4 entries, after regrouping. Every color constant on the components descends to the Hopf image, because its preservation defines a Hopf quotient. Conversely, every invariant color is constant along each edge, and hence on each component. For the 4-point action of $A_5^\tau$, the 2 classes are the diagonal and its complement. Consequently, any graph that it preserves on these 4 vertices has constant off-diagonal adjacency, and its full quantum automorphism group is $S_4^+$.

There is a finite-dimensional test for free orbitals in every degree. Call a word of pairs $(i_1,j_1),\ldots,(i_l,j_l)$ admissible when $i_a=i_{a+1}$ exactly when $j_a=j_{a+1}$, and say that a block detects a word when the corresponding product of coordinate projections is nonzero in that block. We have:

\begin{proposition}\label{one-orbital-block}
For a finite $G\subset S_N^+$, with $N\geq3$, the action has free orbitals in every degree precisely when one matrix block of $C(G)$ detects every admissible word. Such a block has degree at least $N$.
\end{proposition}

\begin{proof}
Assume that each block has an admissible word that it kills. There are finitely many blocks, so we can concatenate their words, inserting an extra pair at each join, whose 2 coordinates differ from the corresponding coordinates of both endpoints. Such a pair exists, because $N\geq3$. The resulting word is admissible, but its product is zero in every block, because it contains the chosen word for that block as consecutive factors. The converse follows by evaluation. Every generator is itself an admissible word, so every projection in one row of a detecting block is nonzero. These projections are orthogonal, and this gives the dimension bound.
\end{proof}

For $A_5^\tau$, a single 4-dimensional Pauli block does the job. In degree $N$, the above test requires a block of degree at least $N$, and hence $|G|\geq N^2+1$, by the additional counit block. We have here the following question:

\begin{question}\label{q-free-orbitals}
For which $N\geq5$ is there a finite quantum permutation group $G\subset S_N^+$ with free orbitals in every degree?
\end{question}

When the detecting block has degree $N$, all its entries have rank one. In this case the test in every degree reduces to finitely many inner products, one for each admissible pair of consecutive entries.

\section{Flat covers and stationarity}

A matrix model for a finite quantum group $G$ is a $C^*$-algebra morphism $\pi:C(G)\to M_K(C(X))$, with $X$ compact. Such a model is called inner faithful if it factors through no proper quantum subgroup, and stationary if averaging the normalized matrix trace against a probability measure on $X$ gives the Haar state. For a transitive $G\subset S_N^+$, a flat model has $K=N$, and each projection $\pi(u_{ij})(x)$ has rank one \cite{bne}. We will describe these models by using the rank matrices of the simple blocks of $C(G)$, as follows:

\begin{definition}\label{s6-1}
Let $G\subset S_N^+$ be finite and transitive.
\begin{enumerate}
\item A block $Y$ is called admissible when its rank matrix $R_Y$ has entries $0,1$.

\item A flat cover is a set $S$ of admissible blocks such that $\sum_{Y\in S}R_Y=J$.
\end{enumerate}
\end{definition}

The flat covers are the solutions of an exact cover problem, the rank matrix of an admissible block being a subset of the $N\times N$ grid, with $d_Y$ points on each row and each column. For a classical group $G\subset S_N$ the admissible blocks are all the elements $g\in G$, with $R_g$ being the permutation matrix of $g$, and the flat covers are the sharply transitive subsets $S\subset G$, which consist of $N$ elements, mapping a given point to all the points. With these notions in hand, we have:

\begin{theorem}\label{s6-2}
Let $G\subset S_N^+$ be finite and transitive.
\begin{enumerate}
\item The flat representations $\rho:C(G)\to M_N(\mathbb C)$ are, up to unitary conjugation, the representations $\pi_S=\bigoplus_{Y\in S}\pi_Y$, with $S$ being a flat cover, and the space of flat representations decomposes into orbits $O_S\simeq U_N/\mathbb T^{|S|}$.

\item The universal flat model is inner faithful precisely when the blocks appearing in flat covers generate the category of representations of $C(G)$, with respect to the tensor products $(\pi_Y\otimes\pi_Z)\Delta$, the conjugation $Y\to\bar{Y}$, and the subrepresentations.

\item The universal flat model is stationary precisely when there are weights $c_S\geq0$ such that the following conditions are satisfied, for any block $Y$:
$$\sum_{S\ni Y}c_S=\frac{Nd_Y}{|G|}$$
In this case $\sum_Sc_S=1$, and all the blocks are admissible, and so $d_Y\leq N$, for any $Y$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Decompose $\rho=\bigoplus_Ym_Y\pi_Y$. The rank of $\rho(u_{ij})$ is then $\sum_Ym_Y(R_Y)_{ij}$, and so $\rho$ is flat precisely when $\sum_Ym_YR_Y=J$. Since each $R_Y$ is nonzero, this forces $m_Y\in\{0,1\}$, the blocks with $m_Y=1$ to be admissible, and the set $S=\{Y|m_Y=1\}$ to be a flat cover. Conversely, any flat cover gives a flat representation $\pi_S$, of dimension $N$. Since $\pi_S$ is multiplicity-free, its stabilizer under the conjugation action of $U_N$ is the unitary group of its commutant, which is $\mathbb T^{|S|}$, and distinct flat covers produce non-equivalent representations.

(2) Let $\rho$ be the direct sum of the blocks appearing in flat covers, and consider the annihilator $I\subset C(G)$ of the category $\mathcal C$ generated by these blocks, as in the statement. Since $\mathcal C$ is stable under tensor products and conjugation, and contains the counit, which is a subrepresentation of $(\pi_Y\otimes\pi_{\bar{Y}})\Delta$, the semisimplicity of $C(G)$ shows that $I$ is a Hopf ideal, contained in $\ker\rho$. Conversely, if $I'\subset\ker\rho$ is a Hopf ideal, the representations of $C(G)/I'$ form a category stable under tensor products, conjugation and subrepresentations, containing the blocks of $\rho$, so $I'\subset I$. Thus $I$ is the largest Hopf ideal contained in $\ker\rho$, and $\rho$ is inner faithful precisely when $I=0$, which means that $\mathcal C$ contains all the blocks. Since the universal flat model has the same kernel as $\rho$, by (1), this gives the result.

(3) Given a probability measure on the space of flat representations, with total weights $c_S$ on the orbits $O_S$, we have, by conjugation invariance of the trace:
$$\int tr(\rho(x))d\rho=\frac{1}{N}\sum_Sc_S\sum_{Y\in S}Tr(\pi_Y(x))=\frac{1}{N}\sum_Y\left(\sum_{S\ni Y}c_S\right)Tr(\pi_Y(x))$$

On the other hand, by Proposition \ref{s1-1} (2) we have $h=\frac{1}{|G|}\sum_Yd_YTr\circ\pi_Y$, and since the functionals $Tr\circ\pi_Y$ are linearly independent, this gives the equations in the statement. Conversely, given weights $c_S\geq0$ satisfying these equations, we can take the measure $\sum_Sc_S\mu_S$, with $\mu_S$ being the Haar measure on $O_S$. Finally, multiplying the equations by $d_Y$ and summing gives $\sum_Sc_S=1$, because $\sum_{Y\in S}d_Y=N$ for any flat cover, and all the right-hand sides being positive, all the blocks must appear in flat covers, and so must be admissible.
\end{proof}

For a group dual, the same proof applies to the quasi-flat models, where the coordinate projections have rank at most one. We must replace $J$ by the matrix with one all-one block per orbit, and the entries of $R_\tau$ are then the character multiplicities of the restrictions of $\tau$ to the abelian groups labeling the orbits. This recovers a result from \cite{opt}, and by the Burnside--Brauer theorem, tensor generation here means that the representations occurring in covers have trivial common kernel. For the classical groups, the criterion simplifies further, as follows:

\begin{proposition}\label{s6-3}
For a transitive group $G\subset S_N$, the following are equivalent:
\begin{enumerate}
\item $G$ has a flat representation.

\item $G$ has a sharply transitive subset $S\subset G$.

\item The universal flat model of $C(G)$ is stationary.
\end{enumerate}
\end{proposition}

\begin{proof}
We know from Theorem \ref{s6-2} that (1) and (2) are equivalent, and that (3) implies (1). Conversely, given a sharply transitive subset $S$, the translates $gS$ with $g\in G$ are sharply transitive too, and each element of $G$ belongs to exactly $N$ of them, counted with multiplicity. Thus the uniform weights $1/|G|$ on the translates satisfy the equations in Theorem \ref{s6-2} (3), whose right-hand sides are $N/|G|$. Finally, observe that all this applies when $G$ has a regular subgroup, because such a subgroup is a sharply transitive subset.
\end{proof}

More generally, a model at height $m$ has fibers of dimension $mN$, and sends every coordinate projection to rank $m$. We write $h_{lin}$ and $h_{stat}$ for the least heights at which an inner faithful, and respectively a stationary model, exist. The regular representation has height $q$ and normalized trace $h$, so we have $h_{lin}\leq h_{stat}\leq q$.

For the finite deformed Fourier examples of Proposition \ref{dita-zero}, induction from the diagonal subgroup gives a stationary model at height one, with the scalar relations of the Hopf image included in the construction. We have:

\begin{theorem}\label{dita-flat}
For every dephased root of unity matrix $Q$, the transitive action associated to $F_X\otimes_QF_Y$ has a stationary flat model at height one.
\end{theorem}

\begin{proof}
We use the presentation in \cite{blowup}. Before imposing the phase relations, the group in each summand $t\in X$ is $\Gamma=A\rtimes Y$, where $A$ is the free abelian subgroup of degree zero. The copy $Y^{(i)}$ at each $i\in X$ projects isomorphically onto $Y$. In the $t$ summand the relations are $r=\Phi_r(t)1$ for $r\in N_Q\subset A$, where $[A:N_Q]=|K_Q|$. The right side is a character of $N_Q$, invariant under conjugation in $\Gamma$. The resulting finite-dimensional algebra has a basis given by representatives of $\Gamma/N_Q$, so its dimension is $|Y||K_Q|$.

Extend the character $r\to\Phi_r(t)$ to a character $\lambda$ of $A$. Such extensions exist, by diagonalizing the sublattice of finite index and taking roots in the circle, and they form a set of size $|K_Q|$. The representation $V_{t,\lambda}=Ind_A^\Gamma\lambda$ satisfies all the phase relations, by conjugation invariance, and it has $|Y|$ inducing lines, indexed by $\Gamma/A=Y$. On each $Y^{(i)}$, a nonidentity element permutes these lines without fixed points, so the restriction is regular, and each Fourier projection of $Y^{(i)}$ has rank one. In the associated magic matrix, the $(i,j)$ block is supported at $t=i-j$, and consists precisely of these Fourier projections. Thus choosing one $V_{t,\lambda}$ at each $t$ gives a flat representation, of dimension $|X||Y|$.

The direct sum over all extensions at fixed $t$ is the regular left module of that summand. Indeed, the quotient of $\mathbb C[A]$ by the phase relations is the direct sum of these character lines, and induction of its regular module to the full summand gives its regular module. Thus uniform choices give the normalized regular trace in each summand. All summands have equal dimension, so their equally weighted sum is the normalized regular trace of $C(G_Q)$, which is the Haar state.
\end{proof}

We now compute the flat covers on 4 points, starting with the exceptional examples. We have:

\begin{theorem}\label{s6-6}
The Kac--Paljutkin quantum group $KP\subset S_4^+$ and the twist $S_4^\tau\subset S_4^+$ have stationary flat models, as follows:
\begin{enumerate}
\item For $KP$, with $C(KP)=\mathbb C^4\oplus M_2(\mathbb C)$, the classical subgroup is, up to conjugation, the Klein group $\mathbb Z_2^2=\{1,(12),(34),(12)(34)\}$, the block $Y$ of dimension $2$ has rank matrix $J-(J_2\oplus J_2)$, there are $2$ flat covers, $\{Y,1,(12)(34)\}$ and $\{Y,(12),(34)\}$, and the weights $1/2,1/2$ produce a stationary model.

\item For $S_4^\tau$, with $C(S_4^\tau)=\mathbb C^8\oplus M_4(\mathbb C)$, the classical subgroup is a dihedral group $D_4\subset S_4$, the block $Y$ of dimension $4$ has rank matrix $J$, the flat covers are $\{Y\}$ and the cosets of the $2$ regular subgroups of $D_4$, and the weight $2/3$ on $\{Y\}$, together with the weights $1/6$ on the $2$ cosets of a regular cyclic subgroup $\mathbb Z_4\subset D_4$, produce a stationary model.
\end{enumerate}
In both cases, the universal flat model is inner faithful and stationary.
\end{theorem}

\begin{proof}
(1) The algebra structure $C(KP)=\mathbb C^4\oplus M_2(\mathbb C)$ is well-known, see \cite{kpa}, and $KP$ is transitive of index 2, by Proposition \ref{s4-2}. The 4 characters form a subgroup $K\subset S_4$ of order 4, and Theorem \ref{s1-6} gives $\sum_{g\in K}R_g+2R_Y=2J$. If $K$ were transitive we would have $\sum_{g\in K}R_g=J$, and so $R_Y=J/2$, which is impossible. Thus $K$ is not transitive, so up to conjugation $K=\{1,(12),(34),(12)(34)\}$, and we have $\sum_{g\in K}R_g=2(J_2\oplus J_2)$, which gives $R_Y=J-(J_2\oplus J_2)$, as stated. Now since the permutation matrices of $K$ are block-diagonal, any flat cover must contain $Y$, and the 2 blocks $J_2$ on the diagonal must be covered by 2 elements of $K$, which gives the 2 flat covers in the statement. The equations in Theorem \ref{s6-2} (3) read $c_1+c_2=4\cdot2/8=1$ for $Y$, and $c_1=c_2=4/8$ for the characters, so the weights $1/2,1/2$ work.

(2) The algebra structure $C(S_4^\tau)=\mathbb C^8\oplus M_4(\mathbb C)$, and the fact that the classical subgroup has order 8, come from \cite{bb}. A subgroup of order 8 of $S_4$ is a Sylow subgroup $D_4$, which is transitive, so that $\sum_{g\in D_4}R_g=2J$. Since $S_4^\tau$ has index 6, Theorem \ref{s1-6} gives $2J+4R_Y=6J$, and so $R_Y=J$. Thus $\{Y\}$ is a flat cover, and the other flat covers are the sharply transitive subsets of $D_4$. To list them, write $r(j)=j+1$ and $s(j)=-j$, on $\mathbb Z_4$. A sharply transitive set translated to contain $1$ has its other elements among $r,r^2,r^3,rs,r^3s$. Neither $r$ nor $r^3$ can coexist with either reflection on this list, because their quotient fixes a point. Thus the only choices are $\langle r\rangle$ and $\{1,r^2,rs,r^3s\}$, which are both regular subgroups, and their cosets give 4 covers consisting of characters. The equations in Theorem \ref{s6-2} (3) read $\sum_{S\ni Y}c_S=4\cdot4/24=2/3$, and $\sum_{S\ni g}c_S=4/24=1/6$ for $g\in D_4$, and the weights in the statement work, because the 2 cosets of $\mathbb Z_4$ partition $D_4$ into 2 sharply transitive subsets.

Finally, in both cases all the blocks appear in flat covers, so the universal flat model is inner faithful, by Theorem \ref{s6-2} (2), and it is stationary, by Theorem \ref{s6-2} (3). For the diagonal corner of $KP$, the characters fixing the point 1 are $1,(34)$, and $(R_Y)_{11}=0$, so $\dim(u_{11}C(KP)u_{11})=2$, while for $S_4^\tau$ the characters fixing 1 are 2 elements of $D_4$, and $(R_Y)_{11}=1$, so this dimension is $2+1=3$, while the index is 6.
\end{proof}

The icosahedral example has 3 blocks of dimension 4, and the left translation by classical characters determines their individual ranks. We have:

\begin{theorem}\label{fiveflat}
For $A_5^\tau\subset S_4^+$, each block of dimension $4$ has rank matrix $J$. The flat covers are these $3$ singleton blocks, and the $3$ cosets of the normal Klein group in $A_4$. Giving each singleton weight $4/15$ and each coset weight $1/15$ yields a stationary model. In particular $h_{lin}=h_{stat}=1$.
\end{theorem}

\begin{proof}
For the twisting Klein subgroup $V\subset A_5$ we have $N_{A_5}(V)=A_4$, and distinct conjugates of $V$ meet trivially. The double coset description of Etingof and Gelaki \cite{ege} gives 3 double cosets of size 16 outside $A_4$, each giving one $M_4(\mathbb C)$ summand, because the intersection is trivial. On each of the 3 cosets in $A_4$ the cocycle class and its conjugate agree, because there is just one nontrivial alternating class on $V$, and these cosets give 4 characters each. Thus we have the following formula, and the classical subgroup is the subgroup $A_4\subset S_4$ of order 12:
$$C(A_5^\tau)=\mathbb C^{12}\oplus M_4(\mathbb C)^{\oplus3}$$

The left tensor product by classical characters permutes the 3 large blocks, giving a homomorphism $A_4\to S_3$. Its kernel contains the normal Klein group, because the image order divides 6, and $A_4$ has no normal subgroup of order 2, or of index 2. Thus the regular Klein subgroup on the 4 points fixes each large block $Y$. The formula $R_{g\otimes Y}=R_gR_Y$ now shows that all the rows of $R_Y$ are equal, and since each column sums to 4, every entry equals 1.

A cover containing a large block consists of that block alone. For characters, 2 permutations have disjoint supports as permutation matrices precisely when their quotient is a derangement. The only derangements of $A_4$ on 4 points are the 3 nonidentity elements of its normal Klein group, so the sharply transitive subsets are exactly its 3 cosets. The weights follow from Theorem \ref{s6-2}, and their sum is $1$. Finally, the corner at a point is $\mathbb C^6$, because 3 scalar characters fix the point, and each large block contributes a rank one corner.
\end{proof}

For the 2 square families, each summand of the function algebra is generated by 2 involutions, by Lemma \ref{square-sectors}, so its blocks are easy to list. They correspond to the inversion orbits on the roots of $z^k=\eta_t$, with $z=s_0s_1$, and a flat cover is obtained by making a choice in each summand, as follows:

\begin{theorem}\label{square-flat}
For $G=D_{2k}^\tau,DC_k^\tau$, a flat cover on $4$ points consists of one inversion orbit in each of the $2$ root sets
$$\{z:z^k=1\},\qquad\{z:z^k=e\}.$$
A pair $\{z,\bar z\}$ with $z\ne\bar z$ specifies one block of dimension $2$, and a real root specifies $2$ characters. The numbers of covers are respectively
$$([k/2]+1)^2,\qquad([k/2]+1)[(k+1)/2],$$
where $[x]$ denotes the integer part. Independent choices of the $2$ orbits, with probability $|\mathcal O|/k$ in each summand, give a stationary flat model. In particular $h_{lin}=h_{stat}=1$.
\end{theorem}

\begin{proof}
Put $z=s_0s_1$, so that $s_0zs_0=z^{-1}$. In an irreducible representation, the eigenvalues of $z$ form one inversion orbit. For a nonreal root we can take $z=diag(\lambda,\bar\lambda)$, and $s_0$ interchanging the 2 basis vectors. This gives one irreducible representation of dimension 2, and both $s_i$ have eigenvalues $1,-1$. For a real root $\lambda$, the 2 irreducible representations are the characters with $(s_0,s_1)=(1,\lambda)$ and $(-1,-\lambda)$. This exhausts the blocks, by diagonalizing $z$.

In each summand, every coordinate in its support must have rank one, and summing 2 complementary coordinates shows that its space must have dimension 2. One nonlinear block works by itself, and 2 characters work precisely when their signs are opposite at both involutions, which pairs exactly the characters at the same real root. Counting inversion orbits gives the formulas. A block of dimension 2 occurs with probability $2/k$, and each character with probability $1/k$. These are exactly the required inclusion probabilities $4d_Y/|G|$, and Theorem \ref{s6-2} gives stationarity.
\end{proof}

For $k=2$ and $e=-1$ we recover the 2 covers of $KP$. At order 20, $k=5$ gives 9 covers, for each of the 2 groups in Corollary \ref{five-four-points}. The program \texttt{exact\_checks.py} enumerates the covers of both summands for $2\leq k\leq18$, and checks their stationary weights.

We can also identify the 4-point examples in the table of diagonals at index 6, as follows:

\begin{proposition}\label{index-six-four}
The transitive $G\subset S_4^+$ of index $6$ are $S_4,S_4^\tau,D_{12}^\tau,DC_6^\tau$. Their classical stabilizers have orders $6,2,2,2$, respectively. In the last $2$ cases the diagonal consists of $2$ characters, and $2$ distinct blocks of degree $2$, each of rank one.
\end{proposition}

\begin{proof}
The order is 24, so the list follows from Theorem \ref{s3-1}. For $S_4$ the stabilizer is $S_3$, and for $S_4^\tau$ the characters act as $D_4$. In either square family, only the identity sector of Lemma \ref{square-sectors} contributes at a diagonal entry. The point is fixed by 2 characters, and the 2 nonreal inversion pairs of 6-th roots of unity give the 2 blocks of degree 2. These use all the 6 dimensions.
\end{proof}

The same square presentation exhibits a group-dual subgroup, for every $k$. Setting the swap sector to zero leaves 2 involutions whose product has order $k$. In the signed difference matrix $v$, the off-diagonal entries vanish in this quotient, and the formulas $\Delta(v_{ij})=\sum_lv_{il}\otimes v_{lj}$ make the 2 diagonal involutions group-like. The resulting Hopf quotient is $\mathbb C[D_k]$, so both $D_{2k}^\tau$ and $DC_k^\tau$ contain $\widehat{D_k}$. By putting now everything together, we obtain:

\begin{corollary}\label{four-flat-all}
Every finite transitive quantum subgroup of $S_4^+$ has a stationary flat model at height one.
\end{corollary}

\begin{proof}
Theorem \ref{square-flat} treats the square families, and the above 4-point computations treat $S_4^\tau$ and $A_5^\tau$. A transitive group dual comes from a single abelian subgroup generating the group, by \cite{bi2}. Thus Theorem \ref{s3-1} leaves the classical transitive groups $\mathbb Z_4,\mathbb Z_2^2,D_4,A_4,S_4$. Each of them has a regular subgroup, and the uniform measure on its cosets is stationary.

More explicitly, all the classical covers in this degree are cosets of regular subgroups. Indeed, translate a sharply transitive set so that it contains the identity. Its other 3 elements must be derangements. If one of them is a 4-cycle $r$, label the points so that $r$ adds one modulo 4. The unused positions are the 2 translations by 2 and 3, and their union is one bipartite 8-cycle, so they are its only 2 perfect matchings. Otherwise, all 3 permutations are double transpositions, and give the Klein group. Thus the above 5 classical groups have respectively $1,1,4,3,24$ covers, as checked by the program \texttt{exact\_checks.py}.
\end{proof}

For a prime $p$, every classical transitive group on $p$ points contains a $p$-cycle, by Cauchy's theorem. Its powers give a flat cover, and the cosets of this cyclic subgroup give a stationary model. In the quantum case, we have the following question:

\begin{question}\label{q-prime-flat}
Up to relabeling the points, which finite nonclassical transitive quantum groups $G\subset S_p^+$ of prime degree $p\geq5$ admit a stationary flat model at height one?
\end{question}

For any candidate, every block $Y$ must occur in a flat cover, and the total weight of the covers containing it must be $pd_Y/|G|$. In particular, a single entry greater than one in a rank matrix rules out stationarity at height one.

\section{Heights of flat models}

On 4 points the first height suffices for stationarity. On 6 points, the least heights for inner faithfulness and stationarity can differ, even when the classical subgroup acts regularly. We begin with an example where both heights can be computed:

\begin{theorem}\label{six}
There is a finite transitive quantum group $G\subset S_6^+$ of order $72$ which has a flat representation, and satisfies
$$h_{lin}(G)=2,\qquad h_{stat}(G)=3.$$
Its universal flat model factors through a quantum subgroup of order $18$.
\end{theorem}

\begin{proof}
Let $\Gamma=S_4$, put $s_i=(i\,4)$ for $i=1,2,3$, and let $K=\langle(123)\rangle$ act on $\Gamma$ by $\alpha_r(g)=rgr^{-1}$. We take the semidirect product of $\widehat\Gamma$ by $K$. Its function algebra is $C^*(\Gamma)\otimes C(K)$, with coproduct on the group basis given by:
$$\Delta(g\otimes\delta_t)=\sum_{rs=t}(g\otimes\delta_r)\otimes(\alpha_{r^{-1}}(g)\otimes\delta_s)$$

Put $p_i^a=(1+(-1)^as_i)/2$, for $a\in\mathbb Z_2$. On the 6 points $(i,a)$ we take
$$u_{ia,jb}=p_i^{a+b}\otimes\delta_t,\qquad t(j)=i,$$
where $t\in K$ is unique. In each row and column, the 2 projections for a fixed $t$ are complementary on the $t$ summand, so $u$ is magic. The coproduct identity for $u$ follows from $\alpha_{r^{-1}}(s_i)=s_{r^{-1}(i)}$ and $\Delta_\Gamma(p_i^a)=\sum_{b+c=a}p_i^b\otimes p_i^c$. Sums and differences of entries recover $1\otimes\delta_t$ and $s_i\otimes\delta_t$, for every $i,t$, so $u$ generates the algebra. Every entry is nonzero. The trivial and sign characters of $\Gamma$, evaluated at the 3 points of $K$, act by $(j,b)\to(tj,b+c)$, with $c\in\mathbb Z_2$. These are the 6 elements of a regular classical subgroup, giving a flat cover.

For a representation of height $m$, let $V_t$ denote its summand at $t\in K$. The condition on the entries says precisely that $\dim V_t=2m$, and that each transposition $s_i$ has its 2 eigenvalues with equal multiplicity on $V_t$. The 3 transpositions are conjugate, and for the 5 irreducible representations of $S_4$ we have the following data:
$$\begin{array}{|c|c|c|c|c|c|}
\hline
&1&\varepsilon_s&B&C&D\\ \hline
\dim&1&1&2&3&3\\ \hline
Tr(s_i)&1&-1&0&1&-1\\ \hline
\end{array}$$

Here $\varepsilon_s$ is the sign, $B$ is the standard representation of $S_3$, pulled back through $S_4/V\simeq S_3$, with $V$ being the normal Klein group, $C$ is the standard representation of $S_4$, and $D=C\otimes\varepsilon_s$. Observe that the dimensions have squares summing to 24.

At height one, every $V_t$ is $1\oplus\varepsilon_s$ or $B$. Both factor through $S_4/V$, and $V$ is $K$-invariant, so all the flat models factor through the semidirect product of $\widehat{S_4/V}$ by $K$, which has order 18. At height 2, the 3 possibilities $C\oplus\varepsilon_s$, $D\oplus1$ and $B\oplus B$ already cover all the irreducible blocks, by using these choices in each $t$. The family that they form is faithful, so $h_{lin}=2$.

In a stationary model, the expected multiplicity of any irreducible $Y$ in each $V_t$ must equal $6m\dim(Y)/72=m\dim(Y)/12$, by the regular trace formula, and these conditions also suffice. At height 2, the expected sum of the multiplicities of $C,D$ is 1. Since $\dim V_t=4$, at most one of them occurs in a fiber. Thus exactly one of them must occur almost surely, leaving no room for $B$, whose required expectation is $1/3$. At height 3 we choose in each $V_t$, with the indicated probabilities:
$$C\oplus D\quad(3/4),\qquad1\oplus\varepsilon_s\oplus2B\quad(1/4)$$

Both choices have dimension 6, and trace zero on the transpositions. Their expected multiplicities are $1/4,1/4,1/2,3/4,3/4$, as required. This proves stationarity at height 3.
\end{proof}

Inner faithfulness and stationarity can differ as well when the least inner faithful height is one, and we have:

\begin{corollary}\label{faithfulsix}
There is a finite transitive quantum group of order $144$ on $6$ points which admits an inner faithful flat representation, and whose universal flat model is not stationary.
\end{corollary}

\begin{proof}
We use the same construction, with a double cover of $S_4$. View $S_4$ as the octahedral subgroup of $PU_2=SO_3$. Lift the half-turn $(14)$ to a traceless Hermitian unitary $w_1\in U_2$, and conjugate it successively by a lift of $(123)$, in order to obtain $w_2,w_3$. Conjugation cycles the 3 lifts, because the cube of the conjugating matrix is scalar. Let $\Lambda=\langle w_1,w_2,w_3\rangle$. This group maps onto $S_4$. A scalar word projects to the identity, so it has even length, because the images are transpositions. Each $w_i$ has determinant $-1$, so the scalar word has determinant $1$, and hence belongs to $\{1,-1\}$. The kernel is nontrivial, because $S_4$ has no faithful representation of dimension 2, as seen from its irreducible representations above. Thus $|\Lambda|=48$.

Replace now $s_i$ by $w_i$, and $\Gamma$ by $\Lambda$, in the above 6-point action. Write $W$ for the defining faithful 2-dimensional representation of $\Lambda$. Its eigenvalues at each $w_i$ are $1,-1$, so taking $V_t=W$ for every $t$ gives a flat representation. This representation is inner faithful. Indeed, take tensor products of blocks supported at $e,\ldots,e,t$. The coproduct formula gives $W^{\otimes l}$, supported at $t$. Every irreducible representation of the finite group $\Lambda$ occurs in a positive tensor power of $W$, because its matrix coefficients separate the group elements, so their products span the function algebra, and the trivial representation also occurs, because $\det(W)^2=1$. Thus the tensor products generate all the blocks.

The standard representation of $S_4$, of dimension 3, pulls back to an irreducible block of $\Lambda$. This block cannot occur in the 2-dimensional fibers of a flat representation, while the Haar state gives it positive weight. Thus the universal flat model is not stationary.
\end{proof}

For this example of order 144, we can determine the other height as well, by counting the expected multiplicities of its blocks. We have:

\begin{proposition}\label{spin-height}
The $6$-point action constructed from the double cover $\Lambda$ in Corollary \ref{faithfulsix} has $h_{lin}=1$ and $h_{stat}=3$.
\end{proposition}

\begin{proof}
Write $W$ for the defining 2-dimensional representation, and $B$ for the 2-dimensional block inflated from $S_3$. Besides the 5 blocks inflated from $S_4$, the irreducible representations of $\Lambda$ are $W,W\varepsilon_s,U=WB$. Indeed, $W\bar W=1\oplus L$, with $L$ being the irreducible 3-dimensional rotation representation of the octahedral group, whereas $B\bar B=1\oplus\varepsilon_s\oplus B$. Thus $W\varepsilon_s\ne W$, and $\dim End(WB)=1$, by the ordinary character inner product. All these 3 blocks have the nontrivial scalar action of the kernel, and their squared degrees add up to 24, accounting for the full group of order 48. Their traces vanish on the $w_i$, because $Tr(W(w_i))=0$.

At height 2, the space at $t$ has dimension 4, so every 3-dimensional constituent must be accompanied by a character. The required expected number of such constituents, summed over the 2 blocks of dimension 3, is $4(3+3)/48=1/2$, but the available expected number of characters is $4(1+1)/48=1/6$. This excludes stationarity. At height 3, we spend probability $1/2$ on the stationary distribution at height 3 for $S_4$ from Theorem \ref{six}, inflated to $\Lambda$, and we take $U\oplus W$ and $U\oplus W\varepsilon_s$, with probability $1/4$ each. All the choices have dimension 6, and zero trace on every $w_i$. Each block of degree $d$ has now expected multiplicity $6d/48$, and independent choices at the 3 summands prove stationarity. Finally, height one is inner faithful, by Corollary \ref{faithfulsix}.
\end{proof}

The program \texttt{exact\_checks.py} verifies these height 3 weights, as rational numbers. The above examples on 6 points belong to a more general construction. Take a finite group $\Gamma$ generated by elements $g_i$ of order $k$, indexed by $i\in\mathbb Z_M$, with a cyclic action of $T=\mathbb Z_M$ sending $g_i$ to $g_{t+i}$. At height $h$, let $\mathcal F_h$ be the set of representations of $\Gamma$ of dimension $hk$, restricting to $h$ copies of the regular representation on each $\langle g_i\rangle$. When this set is nonempty, we write $L_h=\bigcap_{V\in\mathcal F_h}\ker V$. We have:

\begin{theorem}\label{promote}
The crossed coproduct $G=\widehat\Gamma\rtimes T$ has a faithful transitive action on $Mk$ points. At each height $h$ with $\mathcal F_h\ne\emptyset$, its universal model has Hopf image $\widehat{\Gamma/L_h}\rtimes T$, and it is stationary exactly when a probability distribution on $\mathcal F_h$ gives the regular normalized trace of $\Gamma$. Thus both minimal heights agree with those of the group model.
\end{theorem}

\begin{proof}
Let $p_i^a$ be the Fourier spectral projections of $g_i$, labeled by $a\in\mathbb Z_k$, with $\Delta_\Gamma(p_i^a)=\sum_{b+c=a}p_i^b\otimes p_i^c$. On the points $(i,a)$ we take $u_{ia,jb}=p_i^{a-b}\otimes\delta_{i-j}$. These entries are nonzero, and the row and column sums, and the coproduct, follow from the spectral projections and the translating action. Summing in $a$ recovers each $1\otimes\delta_t$, and Fourier inversion then recovers $g_i\otimes\delta_t$. Thus the action has the stated properties, and a representation of height $h$ is exactly a choice $V_t\in\mathcal F_h$, for every $t\in T$.

The family $\mathcal F_h$ is stable under cyclic permutation of the generators, so $L_h$ is invariant, and every model factors through the asserted quotient. At the identity summand, the union of the supports of $\mathcal F_h$ generates $Rep(\Gamma/L_h)$, because their direct sum is faithful on $\Gamma/L_h$, and so its coefficients and their conjugates separate the points of this finite group. At every other $t$, choose a constituent $W$ there. Multiplying on the left by $\bar W$ at the identity summand supplies the trivial representation at $t$, and multiplying then by the identity summand, already generated, gives every block at $t$. This proves the Hopf image statement, by Theorem \ref{s6-2} and its tensor generation argument, which applies to the union of supports at any height.

The Haar trace is the product of the regular trace of the group and of the uniform average on $T$. For stationarity, testing against $a\otimes\delta_t$ shows that each marginal distribution on $V_t$ must realize this regular trace, and conversely, independent copies of any one such distribution suffice. If $\mathcal F_h$ is empty, neither model exists at that height. This proves the equality of both minima.
\end{proof}

The 3 uniform examples with computed heights in \cite{opt} give the following transitive actions on 6 points, where $|G|$ is the order of the resulting quantum group:
$$\begin{array}{|c|c|c|c|}
\hline
\Gamma&(k,M)&|G|&(h_{lin},h_{stat})\\ \hline
S_4\times\mathbb Z_2^2&(2,3)&288&(2,3)\\ \hline
\mathbb Z_3\times SL_2(3)&(3,2)&144&(1,2)\\ \hline
\Gamma_{3,2}&(3,2)&288&(1,3)\\ \hline
\end{array}$$

In particular the group of order 144 in the middle row and the double cover example of Proposition \ref{spin-height} have different stationary heights, in their displayed actions.

For the last row, we can check the 2 heights directly. Its irreducible degrees are $1^9,3^6,9^1$, and its flat representations of degree 3 separate the group elements, by \cite{opt}. At heights one and 2 the block of dimension 9 is absent, and at height 3 it has to occur with probability $9\cdot9/144=9/16$. To see directly that height 3 suffices, observe that the block of dimension 9 restricts to 3 regular copies at each generator. Indeed, it is induced from a character of the abelian normal subgroup with free orbit under $\mathbb Z_3^2$, so every nonidentity power of either generator permutes the 9 inducing lines without fixed points. The remaining constituents can also be arranged with their regular multiplicities, as follows.

In the presentation $\Gamma_{3,2}=A\rtimes\mathbb Z_3^2$, the dual of $A=\mathbb Z_2^4$ has 2 orbits of length 3, besides the trivial orbit and the free orbit. The stabilizers of these 2 orbits are the 2 diagonal lines of $\mathbb F_3^2$, of slopes $1$ and $-1$. Indeed, over $\mathbb F_4$ the 2 commuting actions of order 3 have weights $(\pm1,\pm1)$, paired under simultaneous change of signs. Neither generator fixes an inducing line in any of these orbits, so each of the 6 irreducible representations of degree 3 is itself flat. The 9 characters split into 3 flat triples, namely the translates of the diagonal in $\mathbb F_3^2$. We give the block of dimension 9 probability $9/16$, each tripled block of degree 3 probability $1/16$, and the sum of all the 9 characters probability $1/16$. Each choice has height 3, and expected multiplicity $9d/144$ for a block of degree $d$, and this proves the upper bound, without the height census.

Even on 6 points, the heights can grow with the group. We give a family where the obstruction is visible in the ordinary representations of a group of $2\times2$ matrices, as follows:

\begin{proposition}\label{unbounded-six}
For each prime $p\geq5$ there is a finite transitive action on $6$ points with
$$h_{lin}\geq(p-1)/4,\qquad h_{stat}\geq p/2.$$
In particular, neither minimal height is bounded over all the finite transitive actions on $6$ points.
\end{proposition}

\begin{proof}
In $\Gamma=PSL_2(\mathbb F_p)$, take the classes of the following matrices:
$$a=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad t=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad b=at$$

We have $a^2=b^3=1$. The matrices $t$ and $ata^{-1}$ generate the upper and lower elementary matrices, by taking powers, and hence generate $\Gamma$, by row reduction. Thus $a,b$ generate $\Gamma$. The 3 involutions $a,bab^{-1},b^2ab^{-2}$ generate a normal subgroup, because conjugation by $b$ cycles them. In the quotient we have $a=1$, so the images of $b$ and $t$ agree, and have order dividing both 3 and $p$. Thus the quotient is trivial, and Theorem \ref{promote} gives the 6-point action.

In each sector, a representation of height $h$ of $\Gamma$ has dimension $2h$. The permutation action on $\mathbb P^1(\mathbb F_p)$ is doubly transitive, because the stabilizer of infinity contains all the translations. Thus its permutation representation contains an irreducible representation of degree $p$, the orthogonal complement of the constants. A stationary distribution must give this block positive expected multiplicity, and so $2h_{stat}\geq p$.

For inner faithfulness, at least one sector representation must be nontrivial on $\Gamma$. A representation trivial on $\langle t\rangle$ is trivial on its conjugates, and so on $\Gamma$. Thus, in a nontrivial representation, a nontrivial character of $\langle t\rangle$ occurs. Conjugation by $diag(c,c^{-1})$ permutes these characters by the nonzero squares in $\mathbb F_p$. The orbit has $(p-1)/2$ elements, and this gives $2h_{lin}\geq(p-1)/2$.
\end{proof}

In the $PSL_2(\mathbb F_p)$ family, the obstruction grows with $p$ for both heights. We can instead fix the first height, and ask how large the second one can be:

\begin{question}\label{q-heights}
Is $h_{stat}$ bounded among the finite transitive $G\subset S_6^+$ for which the universal flat model at height one is inner faithful?
\end{question}

Any uniform bound would have to be at least 3. The double cover in Proposition \ref{spin-height} already attains this value, with its defining 2-dimensional representation giving inner faithfulness at height one.

\section{Tori and character detection}

A torus of a compact quantum group $G$ is a closed subgroup which is a group dual, $\widehat{\Lambda}\subset G$. For $G\subset S_N^+$ and $Q\in U_N$, the standard torus $T_Q(G)=\widehat{\Gamma}_Q$ is given by:
$$C^*(\Gamma_Q)=C(G)\Big/\Big<(QuQ^*)_{ij}=0,\ \forall i\neq j\Big>$$

Every torus of $G$ is contained in a standard torus, and the family $(T_Q(G))_{Q\in U_N}$ is called the skeleton of $G$, see \cite{tbg}. We say that the tori jointly detect the character algebra $C(G)_{central}=span(\chi_r|r\in Irr(G))$ when the restrictions to the tori have trivial common kernel on it. In the classical case, we have:

\begin{proposition}\label{s7-1}
For a finite group $G$, the tori are the abelian subgroups, and they jointly detect the character algebra $C(G)_{central}$, which is the algebra of class functions.
\end{proposition}

\begin{proof}
The group dual subgroups of $G$ are the closed subgroups which are both classical and group duals, which are the abelian subgroups. Now if $f$ is a class function, with $f(g)\neq0$, then the restriction of $f$ to the cyclic subgroup $\langle g\rangle$ is nonzero.
\end{proof}

A nonclassical quantum group is called strange when all its tori are classical. The quantum automorphism group of $\mathbb C\oplus M_2(\mathbb C)$ is an infinite example of this phenomenon \cite{tbg}. For a strange quantum group, every torus lies in the classical subgroup, and in particular the 2 have the same skeleton, in a given action.

For a twist, we identify the character spaces via the common coalgebra, by sending $\chi_r$ to $[\chi_r]$. For a twist of a classical group, twisting back recovers character detection, by Proposition \ref{s7-1}. The 3 finite examples below show both what the tori can miss, and what changing the cocycle can recover. We have:

\begin{theorem}\label{s7-5}
For the quantum groups $G=KP,S_4^\tau,A_5^\tau\subset S_4^+$, the following hold:
\begin{enumerate}
\item Every torus of $G$ is classical, and contained in $G_{class}$, which is respectively $\mathbb Z_2^2,D_4,A_4$, and so $G$ is strange.

\item The skeleton of $G$ coincides with the skeleton of $G_{class}\subset G\subset S_4^+$.

\item The tori of $G$ jointly kill a nonzero element of $C(G)_{central}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) In all cases $G$ is not a group dual, because it has irreducible corepresentations of dimension $>1$, namely of dimension 2 for $KP$, and those of $S_4$ and $A_5$ for the twists. For $KP$, a proper torus $\widehat{\Lambda}$ has order dividing 8, by the Nichols--Zoeller theorem \cite{nzo}, so $|\Lambda|\leq4$, so $\Lambda$ is abelian, and $\widehat{\Lambda}$ is classical. For $S_4^\tau$ and $A_5^\tau$, all the algebra blocks have dimension 1 or 4, as seen above. By Theorem \ref{s3-1}, every nonclassical group dual in $S_4^+$ is the dual of a dihedral group, which has a 2-dimensional irreducible representation, and such a representation cannot factor through either algebra. Finally, any classical subgroup is contained in $G_{class}$, and the classical subgroups are as stated, by Theorems \ref{s6-6} and \ref{fiveflat}.

(2) By \cite{tbg}, for a closed subgroup $H\subset G$, with the restricted fundamental corepresentation, we have $T_Q(H)=H\cap T_Q(G)$. With $H=G_{class}$, and since $T_Q(G)\subset G_{class}$ by (1), we obtain $T_Q(G_{class})=T_Q(G)$.

(3) By (1), all the torus restrictions factorize through the restriction to $G_{class}$, which maps $C(G)_{central}$ into the class functions on $G_{class}$. For $KP$ and $A_5^\tau$ the character algebra has dimension $|Irr(G)|=5$, while $\mathbb Z_2^2$ has 4 conjugacy classes, and $A_4$ has 4 conjugacy classes too, so the restriction map has a nonzero kernel. For $S_4^\tau$, consider the class function $f\in C(S_4)$ which is the indicator of the 3-cycles, and write it as $f=\sum_ra_r\chi_r$. The same combination of characters gives a nonzero element $[f]\in C(S_4^\tau)_{central}$. By \cite{bb}, the classical subgroup of $S_4^\tau$ comes from the twist of the restriction map $C(S_4)\to C(D_4)$, which is the same linear map, and so the restriction of $[f]$ to $D_4$ is the restriction of $f$, which is 0, because $D_4$ contains no 3-cycles. In the case of $A_5^\tau$, the same argument shows that the indicator of the 5-cycles of $A_5$ is killed by all the tori. For the 2 group twists, every nonzero character combination is detected after twisting back, by Proposition \ref{s7-1}.
\end{proof}

For $KP$, we can follow the same element of the character space through every twist. The distinction between a twist isomorphism and its action on characters matters here, and we have:

\begin{theorem}\label{alltwists}
On the $5$-dimensional character space of $KP$, the common kernel of the restrictions to all the tori of all the unitary $2$-cocycle twists is
$$\mathbb C(x-y)\oplus\mathbb C(1-xy),$$
where $x,y$ are the $2$ standard grouplike generators of $C(KP)$.
\end{theorem}

\begin{proof}
In the presentation of \cite{kpa}, $x,y$ are distinct commuting grouplike involutions, and there is an invertible generator $z$ satisfying $zx=yz$. Thus $x-y$ is a nonzero difference of 1-dimensional characters, and it vanishes in every commutative quotient. Recall also that all the tori of $KP$ are classical, by Theorem \ref{s7-5}.

Masuoka proved in \cite{mas} that all the right Galois objects of the 8-dimensional Kac--Paljutkin algebra are trivial, up to isomorphism. Applied to the cleft object of a cocycle, this says that the cocycle is a coboundary. The resulting Hopf algebra isomorphism from the twist back to $C(KP)$ is a coinner map, as follows, for a convolution invertible functional $\eta$, with the inverse convention giving the same conclusion:
$$a\to\sum\eta(a_1)a_2\eta^{-1}(a_3)$$

This map fixes each grouplike element, so it carries $[x]-[y]$ to $x-y$, and the twisted algebra has the same commutative quotient obstruction. Every group-dual quotient is commutative, because the coalgebra excludes a group dual of order 8, and the remaining quotient orders divide 8, and are at most 4. Thus every torus kills $[x]-[y]$. In each such quotient the common image of $[x]$ and $[y]$ is an involution, so $1-[xy]$ vanishes there as well.

The 4 grouplikes $1,x,y,xy$ restrict to $1,t,t,1$ on the classical Klein group, with $t\ne1$. Indeed, in the presentation of \cite{kpa}, taking $x=y=-1$ and $z=i$ gives a character with $t=-1$. The restriction of the remaining corepresentation, of degree 2, is a sum of characters of the Klein group, and at least one summand lies outside $\{1,t\}$, because otherwise the coefficients of all the corepresentations would generate, after restriction, only the 2-dimensional algebra spanned by $1,t$. Thus the image has dimension 3. Since the Klein group is itself a torus, the untwisted tori have a kernel of dimension 2 on the character space. The 2 independent differences in the statement already belong to the common kernel over all twists, and this gives equality.
\end{proof}

The square presentation completes the 4-point list, as follows:

\begin{theorem}\label{four-strange}
The finite strange quantum subgroups of $S_4^+$ are exactly $KP,S_4^\tau,A_5^\tau$. In particular, there are infinitely many nonclassical Weyl twists which are not strange.
\end{theorem}

\begin{proof}
The 3 examples are strange by Theorem \ref{s7-5}. For $D_{2k}^\tau$ and $DC_k^\tau$, the identity summand gives the group-dual subgroup $\widehat{D_k}$, as seen after Proposition \ref{index-six-four}, which is nonclassical for every $k\geq3$, and the first family consists of Weyl twists. By Theorem \ref{s3-1}, the remaining finite groups in the 4-point list are classical or group duals, and a nonclassical group dual is itself a nonclassical torus.
\end{proof}

The finite crossed products give a different source of examples. Let a finite group $D$ act by automorphisms on a finite group $P$, and take $C(G)=C(P)\rtimes D$, with the implementing unitaries $v_d$ being group-like. Here the multiplication is crossed, while in Theorem \ref{promote} the algebra was a tensor product, and the coproduct carried the action. These crossed products are quantum permutation groups: $C(P)$ acts by its regular magic matrix, the cyclic subgroups generated by any generating set of $D$ give Fourier magic matrices, and the block sum of these matrices generates $C(G)$. We have:

\begin{proposition}\label{toral-kernel}
Let $b$ be the number of conjugacy classes of $P$ which meet no $D$-invariant abelian subgroup. On the character algebra of $G$, the common kernel of the restrictions to all the group-dual subgroups has dimension $|D|b$, with basis
$$1_Cv_d,\qquad d\in D,$$
where $C$ ranges over the $b$ omitted classes.
\end{proposition}

\begin{proof}
As a coalgebra, $C(G)$ is the sum of the spaces $C(P)v_d$, each of them being a copy of the coalgebra $C(P)$. Thus the character space is the direct sum of the spaces of class functions times $v_d$. For every $D$-invariant abelian subgroup $A\subset P$, the restriction to $C(A)\rtimes D=\mathbb C[\widehat A\rtimes D]$ is a group-dual quotient. Conversely, every torus factors through one of these quotients. Indeed, the image of $C(P)$ is a commutative and cocommutative Hopf algebra $C(A)$, with $A$ invariant, by covariance. Restricting now the coefficient functions at each $d$ gives the stated kernel, which is the finite form of the conjugacy class test in \cite{tbg}.
\end{proof}

For these crossed products we can also recognize strangeness. Assume that $G$ is nonclassical. Then $G$ is strange precisely when $D$ is abelian, and acts trivially on every $D$-invariant abelian subgroup $A\subset P$. Indeed, every torus is contained in one dual to $\widehat A\rtimes D$, and this group is abelian precisely under the 2 stated conditions, taking $A=1$ in order to test $D$ itself.

As an example, take $P=S_3\times S_3$, and $D=\mathbb Z_2$ interchanging the factors. This gives a quantum permutation group of order 72, on 8 points, by using the 2 ordinary actions on 3 points to generate $C(P)$, and a Fourier pair for the involution. Write $T$ for the transposition class of $S_3$, and $C$ for its 3-cycles. A pair $(x,y)$ belongs to an invariant abelian subgroup precisely when $xy=yx$, as seen by adjoining its swapped pair. Up to independent conjugations in the 2 factors, the only missing classes are $T\times C$ and $C\times T$, so the kernel has dimension 4, inside the 18-dimensional character algebra, as checked by the program \texttt{exact\_checks.py}. The group has a nonclassical torus, because the swapped product of 2 copies of the same subgroup of order 2 gives $\widehat A\rtimes D\simeq D_4$.

By decomposing $C(P)\rtimes D$ over the swap orbits, as in the proof of Proposition \ref{matched-blocks}, we obtain 12 scalar blocks from the 6 fixed points of the swap, and 15 blocks $M_2(\mathbb C)$ from its 2-point orbits. In a 2-point block, the center-valued trace of $1_{T\times C}$ is the average of its 2 values, which equals $1/2$ at 6 such blocks, and zero elsewhere. Each block has Haar mass $4/72$, so $h(1_{T\times C})=1/6$. Thus this element of the character algebra is positive, has positive Haar integral, and vanishes on every torus.

A second consequence of the results in \cite{tbg} concerns the quotient by the quantum center. Let $I$ be the common toral kernel in the character algebra, and $P_1$ the projection onto the neutral component of its grading by the chain group. For $G$ finite, any nonzero $x\in I$ gives a nonzero positive element $P_1(x^*x)\in I$, belonging to the character algebra of $G/Z(G)$. The restrictions here are still those of $G$, and a quotient can have additional tori. For $KP$, the 3 nontrivial 1-dimensional corepresentations occur in $V\bar V$, for its 2-dimensional corepresentation $V$, by the fusion rules in \cite{kpa}. Thus the element $x-y$ of Theorem \ref{alltwists} already lies in this neutral part.

For $KP$, the 2 independent differences in Theorem \ref{alltwists} survive every twist. Its quantum center is nontrivial, because the 4 grouplikes have even degree, and the corepresentation of degree 2 has odd degree, in the $\mathbb Z_2$ grading. Twisting a classical group back, on the other hand, detects every nonzero character combination. We have here the following question:

\begin{question}\label{q-tori}
Does there exist a finite quantum permutation group with trivial quantum center, and a nonzero character combination which vanishes on every torus of every unitary cocycle twist?
\end{question}

The quotient of $KP$ by its quantum center illustrates the difficulty with passing to the neutral component. The difference $x-y$ survives in this quotient, whose function algebra is spanned by the 4 grouplikes $1,x,y,xy$. But this quotient is itself a torus, and it detects $x-y$.

\end{document}